\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype}
\usepackage[margin=27mm,top=27mm,bottom=28mm,headheight=14pt,headsep=8mm]{geometry}
\usepackage{booktabs,enumitem,xcolor,graphicx}
\ifdefined\XeTeXversion
\usepackage{unicode-math}
\fi
\usepackage{hyperref}
\definecolor{ink}{HTML}{14283D}
\definecolor{sea}{HTML}{005D60}
\definecolor{calm}{HTML}{465B6A}
\hypersetup{colorlinks=true,bookmarksnumbered=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdftitle={Sharp observation thresholds for minimum entropy production near equilibrium},
 pdfauthor={Ahmet Duman},pdfsubject={Preprint in stochastic thermodynamics}}
\setlist{nosep,leftmargin=1.65em}

\newcommand{\DraftDate}{31 December 2026}
\newcommand{\pname}{Observations and minimum entropy production}
\makeatletter
\def\ps@articlehead{
\def\@oddhead{\vbox{\hbox to\textwidth{\footnotesize\sffamily\color{calm}\pname\hfill A. Duman}\vskip 3pt\color{calm!42}\hrule height.35pt}}
\def\@oddfoot{\hfil\small\thepage\hfil}
\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\Prb}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\RR}{\mathbb R}
\newcommand{\law}{\mathcal L}

\newcommand{\KL}[2]{D\!\left(#1\,\middle\|\,#2\right)}

\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\Zeno}[1]{\href{https://doi.org/10.5281/zenodo.#1}{Zenodo #1}}
\newcommand{\Hex}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\Arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\mysub}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\numberwithin{equation}{section}

\newcommand{\I}{\mathrm i}
\newcommand{\obs}{\mathsf P}
\newcommand{\base}{\mathsf P^0}

\newcommand{\var}{\operatorname{Var}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Sharp observation thresholds for\\[4pt]minimum entropy production near equilibrium\par}
\vspace{10pt}
{\large Ahmet Duman\par}
\vspace{4pt}
{\small\color{calm} \href{https://orcid.org/0009-0009-6005-3490}{ORCID 0009-0009-6005-3490} \enspace $\cdot$ \enspace Preprint \enspace $\cdot$ \enspace \DraftDate\par}
\end{center}
\begin{abstract}
\noindent
We minimize entropy production over stationary Markov realizations on standard Borel spaces, with every hidden state fixed by time reversal. For every stochastically continuous stationary record the values of finite linear programs converge to the minimum, attained whenever finite. Consider an ergodic reversible Markov process with c\`adl\`ag paths, a local density bound and a nonconstant readout in stationarity. Fix the number and maximum length of observation intervals. The joint laws on all such intervals are compatible with records of every minimum cost in $[0,\infty]$. For each $n\ge2$ and fixed duration we construct mixing, time-symmetric records agreeing with equilibrium on any $2n-1$ intervals of that duration, even adaptively. On every window of length $T$ the two relative entropies between the record and equilibrium sum to at most $\alpha^2T$. Yet as $\alpha\downarrow0$ the minimum forced by joint laws at all placements of $m$ readings is of order $\alpha^{-2}$ for $2n\le m<4n$ and asymptotic to $\alpha^{-4}$ for $m\ge4n$. For finite reference chains a separate construction forces divergence using positive-length intervals under a common exponential mixing bound.
\end{abstract}
\section{What an observation budget can conceal}\label{sec:main}

Take the stationary Ornstein--Uhlenbeck process
$\dd X_t=-X_t\dd t+\sqrt2\dd B_t$.
Imagine knowing the exact joint law of three hour-long stretches of its trajectory, for every placement of the three hours. The next interval may even be chosen after seeing the preceding ones. How much entropy production could a record consistent with all these experiments require?

The equilibrium process costs zero. The same data also allow mixing, time-symmetric records of infinite minimum cost. A family approaching equilibrium as $\alpha\downarrow0$ shows how the least compatible cost rises with the observation budget.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Joint laws supplied at all placements & Least compatible cost\\
\midrule
Three hour-long intervals & $0$\\
Four isolated readings & of order $\alpha^{-2}$\\
Seven hour-long intervals & still of order $\alpha^{-2}$\\
Eight isolated readings & asymptotic to $\alpha^{-4}$\\
Entire record & asymptotic to $\alpha^{-4}$\\
\bottomrule
\end{tabular}
\end{center}
One model must fit every placement. We count the readings in each joint law. An experiment may require many such laws. The table is Theorem~\ref{th:main} with $n=2$, $\omega=1$ and $\gamma=\alpha^4$.

\subsection{The cost of a record}

A record $\obs$ is a stationary law indexed by $\RR$ in a Polish space $E$, specified on the evaluation sigma field. A realization is a stationary time-homogeneous Markov process $Z$ on any standard Borel space with a deterministic Borel readout $g(Z_t)$ of law $\obs$. We require the Markov property at deterministic times. Stochastic continuity means continuity in probability at each fixed time. With $F_t=\law(Z_0,Z_t)$ and $F_t^\top$ the transposed law, put
\begin{equation}\label{eq:intrinsic}
     \sigma(Z)=\sup_{t>0} t^{-1}\KL{F_t}{F_t^\top},
        \qquad \Sigma(\obs)=\inf_{Z\ {\rm realizing}\ \obs}\sigma(Z).
\end{equation}
We use natural logarithms and $\inf\varnothing=\infty$. Reversal fixes every hidden state.

A record is \emph{time symmetric} if its own law is invariant under reversal, and \emph{equilibrium} if it admits a reversible Markov realization. Our alternatives have zero observed time asymmetry. If internal variables can change sign under reversal, the realizations we construct for Theorem~\ref{th:main} admit a reversing involution and the cost under that convention is zero. Relating \eqref{eq:intrinsic} to heat requires physical assumptions including local detailed balance \cite{seifert,maes}.

The hidden path divergence from reversal on $[0,T]$ equals $T\sigma(Z)$. On an ordered partition it is the sum of the edge divergences at successive gaps, by the Markov property. For any $t>0$, subdividing $t$ into $l$ equal steps gives a rate at $t/l$ at least that at $t$ by data processing. Fill $[0,T]$ with these steps and let $l\to\infty$. Taking the supremum over partitions gives the divergence on the evaluation sigma field. For a finite chain with generator $Q$ and stationary law $\rho$ the jump likelihood gives the usual ordered sum $\sum_{i\ne j}\rho_i Q_{ij}\log(\rho_i Q_{ij}/(\rho_j Q_{ji}))$, with zero numerators omitted.

For $m\ge1$, $0\le W<\infty$, let $\Sigma_{m,W}$ be the infimum when only joint laws on every union of at most $m$ closed intervals of length at most $W$ are prescribed. Thus $\Sigma_{m,0}$ uses all lists of at most $m$ readings. Write $V$ for either $\Sigma(\obs)$ or $\Sigma_{m,W}(\obs)$. A list is admissible if unrestricted in the first problem, or covered by the allowed intervals in the second.

\begin{theorem}[Realization and finite certificates]\label{th:closure}
For a stochastically continuous stationary record in either problem, if $V<\infty$ a minimizing Markov process exists on a compact metric space with c\`adl\`ag paths and a Borel readout. There are explicit finite linear programs with values
\begin{equation}\label{eq:closure}
              v_j\le V,\qquad V=\lim_{j\to\infty} v_j=\sup_{j\ge2}v_j.
\end{equation}
For each $j\ge2$ the dual gives a finite sum $f$ of bounded continuous functions on admissible dyadic lists, satisfying
\begin{equation}\label{eq:dualsigma}
      \E_{\obs} f=v_j,\qquad \E_{g(Z)}f\le\sigma(Z)
\end{equation}
for \emph{every} stationary Markov model with readout in $E$, regardless of its continuity. In the full problem $V$ also equals the infimum of $\liminf_i\sigma(Z^i)$ over sequences of finite stationary jump models whose readouts converge weakly to $\obs$ on each finite list. When $E$ is finite and $\obs$ has a c\`adl\`ag version, the same holds for convergence in total variation on every bounded path window.
For every fixed $W\ge0$,
\begin{equation}\label{eq:increasing}
            \Sigma_{m,W}(\obs)\ \uparrow\ \Sigma(\obs)
                                    \qquad (m\to\infty).
\end{equation}
\end{theorem}

A score can thus be chosen to rule out every model of cost below any given $A<V$, with a positive margin. The programs need not be small. Theorem~\ref{th:main} explains why a bound on list size cannot work uniformly.

\subsection{Exact agreement near equilibrium}

Let $X$ be a stationary ergodic reversible Markov process with right-continuous paths having left limits (c\`adl\`ag) in a Polish space, stationary law $\pi$ and semigroup $P_t$. Let $\base$ be the law of $g(X_t)$ for a Borel map $g$ such that $g_\#\pi$ is not a point mass. For some $\tau>0$ and measurable $B$ with $\pi(B)>0$ suppose
\begin{equation}\label{eq:local}
     P_\tau(x,\dd y)=k_x(y)\pi(\dd y),\quad
      \|k_x\|_2\le M<\infty\quad(\pi\text{-almost every }x\in B).
\end{equation}
Every finite irreducible reversible chain satisfies \eqref{eq:local}. Section~\ref{sec:windows} treats restricted densities and independent products. For the opening example, $P_\tau(x,\cdot)$ is normal with mean $\e^{-\tau}x$ and variance $1-\e^{-2\tau}$. The density ratio against the standard Gaussian is square integrable with a common bound for $x$ in any bounded interval.

\begin{theorem}[Two observation thresholds]\label{th:main}
Fix $n\ge2$, $W<\infty$ as above and $\omega>0$. There are stationary, mixing, time-symmetric records $\obs=\obs^{\alpha,\gamma}$ of finite cost for $0<\alpha\le1/2$ and $0<\gamma\le1$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=3pt]
\item The joint law on every collection of $2n-1$ intervals of length at most $W$ is exactly the equilibrium law $\base$, even for adaptively chosen intervals.
\item For every $T>0$, writing a subscript $T$ for restriction to $[0,T]$,
\begin{equation}\label{eq:windowbounds}
 \left\|\log\frac{\dd\obs_T}{\dd\base_T}\right\|_\infty\le\alpha T,\qquad
         \KL{\obs_T}{\base_T}+\KL{\base_T}{\obs_T}\le\alpha^2 T .
\end{equation}
\item As $\gamma/\alpha^2\to0$, for some $c>0$ depending only on the fixed data,
\begin{equation}\label{eq:orders}
\begin{array}{c@{\quad}l}
 m<2n & \Sigma_{m,W}=0,\\[2pt]
 2n\le m<4n & c\alpha^2\omega^2\ \le\ \gamma\Sigma_{m,0}
                        \ \le\ \gamma\Sigma_{m,W}\ \le\
                           (1+o(1))\alpha^2\omega^2,\\[2pt]
 m\ge4n & \gamma\Sigma_{m,0},\ \gamma\Sigma_{m,W},\
                                      \gamma\Sigma\ \longrightarrow\ \omega^2 .
\end{array}
\end{equation}
\end{enumerate}
For each $\alpha$ a further mixing example satisfies (i), (ii) and $\Sigma_{2n,0}=\infty$.
\end{theorem}

For a continuous observation of duration $T$, \eqref{eq:windowbounds} and Pinsker's inequality put even the infinite-cost example within $\alpha\sqrt{T/2}$ of equilibrium in total variation. For finite reference chains, Section~\ref{sec:fast} separately obtains divergence with common exponential mixing, certified by the first extra interval when $W>0$.

The agreement in (i) holds for the entire underlying state coordinate before application of $g$. Adaptive sampling refers to these versions with independent randomization allowed. Their Borel readouts are stochastically continuous. Stationary c\`adl\`ag states have no fixed jumps, and bounded Borel functions can be approximated in the common marginal by bounded continuous functions. Mixing means decay of covariance for each pair of fixed bounded path statistics.

\mysub{Every cost is compatible.}
Fix any finite budget $m,W$ and $0<\alpha\le1/2$. Among stochastically continuous, stationary, time-symmetric records agreeing with $\base$ on those experiments and satisfying \eqref{eq:windowbounds}, the full minimum $\Sigma$ takes every value in $[0,\infty]$. Indeed choose $2n>m$ in Theorem~\ref{th:main}. This gives infinity and arbitrarily large finite values. Mix a finite example with $\base$ by one initial choice. The data and bounds persist by linearity of the density bounds and convexity of relative entropy. By \eqref{eq:closure}--\eqref{eq:dualsigma}, $\Sigma$ is the supremum of affine scores taken over all targets and resolutions. Thus on this segment it is convex, lower semicontinuous and finite at both ends, hence continuous throughout. The intermediate mixtures need not be mixing. For discrete transition marks, Fathi \cite[Theorem 26]{fathi} realizes every finite cost above a positive threshold, including the threshold, by relabeling one finite matrix while fixing a particular word law and entropy rate.

\subsection{Earlier results and the method}

Observed time asymmetry gives entropy bounds \cite{roldan}, but hidden dynamics can require more \cite{skinner,ehrich,nitzan,sensor}. F\"ollmer, Wu and Yor \cite[Theorem 5.1 and pp.\ 471--472]{fwy} constructed non-Brownian processes equivalent to Wiener measure on a finite horizon. They preserve the whole law outside any omitted interval of prescribed length, using products of conditionally centered bridge variables, and discuss extension to Markov laws. This already preserves bounded windows whenever they leave such a gap. See also Parthasarathy \cite{partgauss} for discrete-time Gaussian marginals.

Zhang \cite{zhang} forces arbitrarily high cost per step with three binary frames despite equilibrium pair data. Douglas and Mghirbi \cite[Theorem A and Appendix A]{douglas} match independent fair signs at any $k$ discrete times, with arbitrarily high finite cost witnessed by observed asymmetry. For transition marks, Fathi \cite[Theorem 11]{fathi} obtains arbitrarily high cost at fixed size for any strictly positive stationary reversal-invariant word table and interior entropy rate.

Cao and Xiao \cite[Theorem 1.1 and (2.1)]{cao} match a symmetric telegraph law at any $k\ge2$ times with the minimum $2k$ states. They differ at every $k+1$ distinct times and certify positive cost at each equal spacing. Gladden \cite[Theorems 1 and 5]{gladden} matches a thermal short movie and any $2m$ preassigned complete visits under crossing-Palm sampling, with diverging finite-model costs for increasingly accurate longer movies. Jiang \cite{jiang} obtains an unbounded hierarchy for factorial moment densities of unmarked events. See also the delayed witnesses and robust certificates for PC-90064 \cite{pc,asagiri,chen,zcdelay,qian}.

Here the agreement holds on arbitrary placements of whole intervals. We implement the bridge cancellations with positive rates. Second moments reveal a hidden rotation. Fourth moments determine how often the rotation must be active. A lower bound from two filtered windows turns this distinction into the two cost thresholds.
\section{Linear programs and a limiting realization}\label{sec:closure}

We prove Theorem~\ref{th:closure}. Its last claim follows from \eqref{eq:dualsigma}. Each full-law score bounds $\Sigma_{m,0}$ from below once $m$ reaches its largest list size. Also $\Sigma_{m,0}\le\Sigma_{m,W}\le\Sigma$, with both restricted minima nondecreasing in $m$.

Aznagulov \cite[Theorems 5 and B]{azna} studies fixed-size attainment and certificates with a state price. Among finite models Wang \cite[Theorem 1]{wang} separates exact and approximate costs, and Schubr \cite[Theorem 1.1]{schubrnon} gives cases of nonattainment. Schubr \cite[Theorem 1.1]{schubrtable} characterizes the tables possible for a finite irreducible chain at one prescribed list of times. Chen \cite{chen} studies positivity and reconstruction at \emph{fixed} spacing under finite-rank hypotheses. Here the spacing tends to zero and the limiting realization need not be finite. Fathi \cite[Proposition 5]{fathi} proves a discrete window limit and attainment using compact coordinates for future transition marks. Douglas and Mghirbi \cite[Theorem B]{douglas} study scores with a reversal allowance. Even at zero cost, reversible extensions pose a distinct question \cite{arveson,petkov}.

\subsection{Prediction tables}\label{sec:quant}

Jiang \cite[Supplement, (S3)--(S5)]{jiangstats} groups states by predictions and averages their flows. Blaschke \cite[proof of Theorem 3]{blaschke} recovers a finite-alphabet path relaxation using grid scores, prediction tables and Poisson playback. We enumerate rounded predictions \emph{before} optimizing. This makes both the prediction identities and the data constraints linear in stationary flows, even for restricted lists.

Take $j\ge2$, mesh $\delta=2^{-j}$, $N=j2^j$ steps and $\epsilon=1/j$. Lists now index subsets of $\{0,\ldots,N\}$ at this mesh. For finite $E$ use its letters directly. Otherwise fix a bounded compatible metric and the first $d=j$ points $x_a$ of a dense sequence. With $r(x)=\min_a d_E(x,x_a)$ let $\rho_a(x)$ be proportional over $a$ to
\[
                         (r(x)+1/j-d_E(x,x_a))_+ .
\]
At the distinct grid times draw letters independently given the record, with these continuous probabilities. A chosen point lies within $r(x)+1/j$ of $x$. Let $b_J$ be the resulting word law on the admissible list $J$. Its entries are expectations of continuous products. Write $d$ for the alphabet size in either case. Use $\|v\|_{\rm TV}=\tfrac12\sum |v_i|$ for differences of equal-mass vectors.

\mysub{States.}
Let $\mathcal I$ consist of the nonempty admissible future lists in $\{1,\ldots,N-1\}$. Put $l=\max_{I\in\mathcal I}|I|$ and $R=\lceil4Nd^l/\epsilon\rceil$. Enumerate every combination of a present letter $a_i$ and a probability vector $v_i(I)$ in multiples of $1/R$ on the $d^{|I|}$ words for each $I\in\mathcal I$. These are fixed candidate states $i$, with no consistency assumed among the tables. Put $v_i(\varnothing)=1$. Define $u_i(I)=v_i(I)$ for future lists including the empty list. For admissible $J$ through step $N-1$ containing zero, put $u_i(J)=\delta_{a_i}\otimes v_i(J\mathbin{\backslash}\{0\})$. Write $I-1$ for the list shifted back one step, with $\varnothing-1=\varnothing$.

\mysub{Flows.}
Use nonnegative variables $F_{iq}$ with equal row and column sums $p_i$ and total mass one. Impose
\begin{align}
 \left\|p_i v_i(I)-\sum_q F_{iq}u_q(I-1)\right\|_{\rm TV}
     &\le\tfrac{\epsilon}{4N}p_i &&(i,\ I\in\mathcal I),\label{eq:row}\\
 \left\|\sum_{i,q}F_{iq}\,\delta_{a_i}\otimes
           u_q((J\mathbin{\backslash}\{0\})-1)-b_J\right\|_{\rm TV}
     &\le\epsilon/2 &&(0\in J,\ J\text{ admissible}).\label{eq:table}
\end{align}
Here $\delta_{a_i}$ is a point mass. Stationarity permits starting each data list at zero. Only the second line uses the data, and all absolute values are expressible by linear inequalities.

\mysub{Objective.}
Set $\eta=\epsilon/(4N)$, $G=(1-\eta)F+\eta F^\top$. Minimize
\begin{equation}\label{eq:linearprogram}
        v_j=\min\ \delta^{-1}\sum_{i,q} z_{iq},\qquad
   z_{iq}\ge sG_{iq}-(\e^s-1)G_{qi}
                    \quad(s\in\delta\mathbb Z,\ |s|\le4j).
\end{equation}
The size can be very large. For each feasible flow the minimized objective differs from $\delta^{-1}\KL{G}{G^\top}$ by at most $\delta$, from below. Indeed for $x=G_{iq}>0$, $y=G_{qi}$, the unrestricted maximum is $x\log(x/y)-x+y$ at $s_*=\log(x/y)$ with $|s_*|\le\log(1/\eta)<4j$. A grid point at distance $|u|\le\delta$ loses only $x(\e^u-1-u)\le x\delta^2$. Zero pairs cost nothing. Sum and cancel the linear terms.

\mysub{Why the program bounds every competitor.}
Sample a competing process at mesh $\delta$ and include its fresh letter in the state. Its edge divergence is unchanged, since the same two letter kernels multiply both orientations. Round each conditional future table to denominator $R$ by flooring the counts and distributing missing units to the largest remainders, breaking ties in word order. Each entry changes by at most $1/R$, so the total variation error is at most $\epsilon/(8N)$. Push the edge law to these rounded states, obtaining $F$. The Markov property gives \eqref{eq:row} by conditioning on the next state, paying one rounding error on either side. Likewise \eqref{eq:table} holds even if the model's letter tables were within $\epsilon/4$ of the target separately. By convexity and data processing
\[
             \KL{G}{G^\top}\le\KL{F}{F^\top}\le\delta\sigma.
\]
Feasibility follows directly from the target letter sequence. Send each block of $N$ letters to its first letter and the point masses on its future subwords. Take $F$ to be the joint law of two successive overlapping block states. Stationarity gives balance, their overlap gives the row identities and their union gives all target tables. Thus the program has an optimum and $v_j\le V$. By linear programming duality an optimal dual vector exists. Only the right-hand sides depend on $b_J$, so this vector remains dual feasible at every other table, giving an affine lower bound exact at the target. Taking the corresponding linear combination of continuous letter products, including the intercept, proves \eqref{eq:dualsigma}. Moreover $v_j>A$ excludes models of cost at most $A$ even with the preceding $\epsilon/4$ tolerance.

\mysub{From a solution to a chain.}
Take an optimal $F$ and discard zero-mass states. For its chain $F_{iq}/p_i$, the true prediction on each admissible list $I$ through step $N-1$ differs from $u_i(I)$ by at most $(\max I)\epsilon/(4N)$ in total variation, with zero error for the empty list. This follows by induction on the last step using \eqref{eq:row}, since adjoining a deterministic present letter cannot increase the error. Thus \eqref{eq:table} gives error at most $3\epsilon/4$ on every prescribed list. Replacing $F$ by $G$ uses the reversed transition with probability $\eta$ at each step, increasing the error by at most $N\eta$. We have obtained a stationary chain with table errors at most $\epsilon$ and cost per unit time at most $v_j+\delta$.

\subsection{A common hidden space at all resolutions}\label{sec:compact}

Take a subsequence along which $v_j\to C=\liminf v_j<\infty$. Use the chains of $G$ with readout at the chosen alphabet points. Their admissible dyadic laws converge to the target's by the table bounds, stationarity and the vanishing quantization error at each point. At each fixed dyadic lag $t>0$ let $P_t$ be the $t/\delta$-step kernel, defined for all sufficiently fine meshes. Endpoint divergence at this lag is at most $t(v_j+\delta)$ by projection of the successive edges.

Embed $E$ in a countable product of unit intervals using bounded distance coordinates to a dense set. This is a topological embedding with Borel image. For each chain form the same countable list of expressions in its state. Start with these readout coordinates and the constant one. Close under products and $f\mapsto P_t f$ for positive dyadic $t$. Give arbitrary values in $[0,1]$ to expressions at still unresolved scales. In the common compact cube of expression values, pass to simultaneous weak limits of the stationary law and the two-time laws for all positive dyadic lags. Denote them by $\mu$ and $\Gamma_t$. The marginals of $\Gamma_t$ are $\mu$, and
\[
                 \KL{\Gamma_t}{\Gamma_t^\top}\le Ct
\]
by data processing and lower semicontinuity.

Disintegrate $\Gamma_t$ to obtain a Markov operator on $L^2(\mu)$, again denoted $P_t$. It sends each expression coordinate $f$ to the named coordinate $P_t f$. Indeed the identity
\[
        \int a(x)f(y)\dd\Gamma_t(x,y)
                   =\int a(x)(P_t f)(x)\dd\mu(x)
\]
with the named coordinate on the right passes to the limit for each polynomial $a$ of the coordinates, hence by density for all $a\in L^2$. Products and the identities $P_t(P_s f)=P_{t+s}f$ hold almost surely on coordinates because they are closed conditions, eventually valid at every fixed choice of scales. Their linear span is dense by the product identities and Stone--Weierstrass. Thus the dyadic semigroup law holds on $L^2$. Iterating the identities for products and predictions recovers the polynomial moments of the embedded readouts on each prescribed dyadic list, hence its whole law. The embedded marginal lies in the image of $E$ almost surely. Use the Borel inverse there and a fixed letter elsewhere.

Except for $m=1,W=0$, settled by a constant path drawn from the embedded marginal, the data include all pairs at sufficiently small lags. Their laws imply strong continuity at zero on each readout coordinate. Indeed $\|P_t f-f\|_2^2$ is at most the mean square increment of $f$, which equals $2\|f\|_2^2-2\langle f,P_t f\rangle$. Thus continuity is equivalent to vanishing mean square increments and is preserved by products of bounded functions. It is preserved by the dyadic operators by commutation and contraction. Induction and density give strong continuity at zero on $L^2$. Since $\|P_{t+s}f-P_t f\|_2\le\|P_s f-f\|_2$, the operators extend uniquely and strongly continuously to real times.

The dyadic couplings tending to any real lag have a unique weak limit, by testing continuous products against the extended operator. They supply the kernels by disintegration and the same divergence bound by lower semicontinuity. Semigroup identities up to $\mu$-null sets suffice for consistent stationary finite-dimensional distributions. Each consistency check uses only finitely many kernels with the same intermediate marginal. The extension theorem and a monotone class argument give a process Markov at each deterministic time. Every admissible real list is a limit of admissible dyadic lists, contracting toward zero before rounding if $W>0$. Continuity of the embedded moments gives all required laws. These determine each restriction on the evaluation sigma field. Thus $V\le C$, proving \eqref{eq:closure} and attainment. If instead $\liminf v_j=\infty$, then $v_j\le V$ already gives \eqref{eq:closure}.

\mysub{Regularization.}
For each coordinate $f$ and integer $b\ge1$ use the resolvent coordinate $U_{b,f}=b\int_0^\infty\e^{-bs}P_s f\dd s$ in $L^2$, choosing a representative in $[0,1]$ \cite{knight}. Since $\e^{-bt}P_t U_{b,f}\le U_{b,f}$, its values along the process times $\e^{-bt}$ form a supermartingale. On bounded intervals the upcrossing inequality gives one-sided limits along rationals. Right limits are modifications by mean square continuity. Removing the exponential gives countably many c\`adl\`ag coordinates in a compact cube. As $U_{b,f}\to f$ in $L^2$, a common subsequence recovers all old coordinates $\mu$-almost surely, with a fixed default off the Borel set of convergence. These inverse identities at each fixed time transfer every finite past-cylinder Markov identity and preserve each edge divergence by data processing in both directions.

\mysub{Approximation in the full problem.}
For $K$ the transition matrix of $G$, run the jump model of generator $(K-I)/\delta$, whose cost is exactly $\delta^{-1}D(G\|G^\top)$. This plays the chain at independent Poisson ticks of rate $1/\delta$ \cite{gladden,jiangstats,blaschke}. On each fixed time window the chance of needing more than $N$ ticks tends to zero. Until then the entire grid word is within $\epsilon$ of the emitted target word in total variation. The tick count times $\delta$ converges in probability to elapsed time. By independence, stationarity, stochastic continuity and vanishing quantization error this gives the asserted finite-list convergence. The reverse bound on every approximating sequence follows directly by testing \eqref{eq:dualsigma}.
\subsection{Keeping the jump times}\label{sec:timed}

For a finite alphabet and c\`adl\`ag paths the full minimum also equals Blaschke's relaxation \cite{blaschke}, using convergence in total variation on every bounded path window. The new issue is to deduce the necessary regularity of the jump times from finite cost alone. Suppose $\Sigma<\infty$ and take a realization of finite cost $\sigma$.

\mysub{Absolute continuity.}
On $[0,T]$ take $h=T/N$ and let $K$ be the hidden transition at lag $h/2$. Compare the hidden chain sampled every half step to the reversible chain with the same stationary marginal and transition $(K+K^*)/2$. By convexity in the second argument their divergence is at most $T\sigma/2$. See \cite[Lemma D.0]{azna} for the analogous generator comparison with a sharper constant. Retain only the letters at whole steps. The comparison law now comes from the positive semidefinite Markov operator $S=((K+K^*)/2)^2$.

Let $E_a$ project onto the states with letter $a$, and $A_a=E_a S E_a$. A word with $k$ changes has probability given by a product of the run operators $A_a^\ell$ on $E_a L^2$, with $\ell$ the number of steps within each run, joined by factors $E_a S E_b$, $a\ne b$, between constant unit vectors. At each change use
\[
 E_a S E_b=-E_a(I-S)^{1/2}(I-S)^{1/2}E_b,\qquad
 \|(I-S)^{1/2}E_a A_a^r\|^2
 \le \sup_{0\le x\le1}(1-x)x^{2r}\le (2r+1)^{-1}.
\]
Split each run's powers as evenly as possible between its two ends. For runs of $n_i,n_{i+1}$ letters the change between them costs at most $2/\sqrt{n_i n_{i+1}}$ in operator norm. Thus the word probability is at most $(2h/\eta)^k$ if each $n_i\ge\eta/h$.

Fix the successive letters and a compact Lebesgue-null set of $k$ ordered jump times strictly inside the simplex, with all gaps including the two end gaps larger than $2\eta$. For $h<\eta$ every rounded run has at least $\eta/h$ letters. Rounding the times up uses $o(h^{-k})$ grid cells, since their union lies in a shrinking neighborhood of that set. Hence their total comparison probability $q$ tends to zero. Their true probability $p$ satisfies $p\log(1/q)\le T\sigma/2+\log2$ by data processing. The corresponding exact jump event lies in these grid events, hence has probability zero. Finite-alphabet c\`adl\`ag paths have finitely many jumps on compact intervals, with no fixed jumps by stationarity. Inner regularity proves that the jump times at any prescribed successive letters have a joint density.

\mysub{Playback in total variation.}
Let $R$ be the law on $[0,\infty)$ of the stationary chain on the letters with unit off-diagonal rates. The target has a density $u$ against $R_L$ for $L=T+1$. Approximate $u$ in $L^1(R_L)$ by a bounded cylinder density $f$. For $X$ of law $R$ and independent Poisson count $N_t$ of rate $1/\delta$ set $Y_t=X_{\delta N_t}$. Weighting by $u(X)$ gives target playback through $T$ except for the vanishing overrun event $\delta N_T>L$. Replacing $u(X)$ by $f(X)$ costs at most $\|u-f\|_1$, then replacing $f(X)$ by $f(Y)$ costs $o(1)$ since $X,Y$ agree at each fixed time with probability tending to one.

For $Q$ the generator of $R$, the generator $(\exp(\delta Q)-I)/\delta$ of $Y$ tends to $Q$. Coupling at common bounded-rate ticks \cite{blaschke} gives total variation convergence through $L$, hence the law weighted by $f(Y)$ tends to $fR_L$. Let the density error vanish. The optimized words add at most $\epsilon+\Prb(N_T>j/\delta)$. The reverse bound follows from finite lists even for $\Sigma=\infty$. This proves Theorem~\ref{th:closure}.\hfill\qedsymbol

In fact such path approximation without a uniform cost bound is possible exactly when $\obs_L\ll R_L$ for all $L$. This suffices by playback and unconditional grid feasibility. Conversely finite jump readouts have densities for their jump times by uniformization, and domination by $R_L$ persists under total variation limits.
\section{One test for persistent and rapid oscillations}\label{sec:clock}

Let $D^-_t$ and $D^+_t$ be translates of complex statistics of a stationary record, measurable respectively from times through $t$ and from $t$ onwards. Assume $\|D^\pm\|_2\le1$ and $|D^\pm|\le M$ with $M>0$. Write $C(t)=\E[\overline{D^-_0}D^+_t]$. For frequency $\omega$, delay $T$ and averaging length $L$, all positive, set
\begin{equation}\label{eq:double}
     b=\left|L^{-2}\int_0^L\!\!\int_0^L
            \e^{-\I\omega(u+v)} C(T+u+v)\dd u\dd v\right| .
\end{equation}

\begin{prop}[Two filtered windows]\label{prop:clock}
For a stochastically continuous record of finite minimum cost,
\begin{equation}\label{eq:ric}
                M^2(1-b)\Sigma\ \ge\ T(\omega\sqrt b-2/L)_+^2 .
\end{equation}
\end{prop}

Dissipation can be bounded using correlation asymmetry \cite{raux,ma}, spectra, currents and phase measurements \cite{dechantspectrum,zheng,gladdenphase}. Goel \cite[Theorems 2--3 and Proposition 3.1]{goel} uses past projections and harmonic filtering of a bounded real instantaneous readout to obtain sharp clock bounds. Here two arbitrary half-record statistics enter through an observable cross-correlation. Neither has to be an instantaneous function in a competing Markov model.

\begin{proof}
Write $\langle f,g\rangle=\int\overline f g\dd\mu$ for a realization of cost $\sigma<\infty$, stationary law $\mu$ and transition operators $P_t$. If $|g|\le M$, then
\begin{equation}\label{eq:sector}
   (\Im\langle g,P_hg\rangle)^2
       \le M^2 h\sigma\big(\|g\|_2^2-\Re\langle g,P_h g\rangle\big).
\end{equation}
Indeed write its edge law as $F=(1+u)S$ for $S=(F+F^\top)/2$. By antisymmetry
\[
        \int u^2\dd S\le\int u\operatorname{arctanh} u\dd S
                        =\tfrac12\KL{F}{F^\top}\le h\sigma/2 .
\]
The imaginary part equals the integral of $u(x,y)\Im(\overline{g(x)}g(y))$ against $S$. Bound the second factor by $M|g(y)-g(x)|$ and use Cauchy--Schwarz. The adjoint satisfies the same bound by transposition.

Let $f^\pm$ be the conditional means at zero given the current hidden state. Conditional independence at the ends of a gap gives $C(t)=\langle f^-,P_t f^+\rangle$. For $h=L/N$ and an integer $J\ge1$ set $T_h=2Jh$. Let $b_h$ be \eqref{eq:double} with delay $T_h$ and left Riemann sums of mesh $h$. Form
\[
    g_+=N^{-1}\sum_{j=0}^{N-1}\e^{-\I\omega jh}P_{jh}f^+,\qquad
    g_-=N^{-1}\sum_{j=0}^{N-1}\e^{\I\omega jh}P_{jh}^* f^- .
\]
Then $b_h=|\langle P_{Jh}^*g_-,P_{Jh}g_+\rangle|$. One of these two vectors has norm at least $y=\sqrt{b_h}$. Use that side, writing $P$ for its semigroup and $g$ for its average.

Let $u_i=P_{ih}g$, $x_i=\|u_i\|_2$. Then $1\ge x_0\ge\cdots\ge x_J\ge y$. The two boundary terms of the shifted sum give $\|u_{i+1}-\e^{\pm\I\omega h}u_i\|_2\le2h/L$, hence $\|u_{i+1}-u_i\|_2\le h(\omega+2/L)$. Assume $y>0$. With $a_h=(|\sin(\omega h)|/h-2/(Ly))_+$ we have $|\Im\langle u_i,u_{i+1}\rangle|\ge h a_h x_i^2$. Apply \eqref{eq:sector} with $|u_i|\le M$ and expand the squared increment to get
\[
    2h a_h^2\le M^2\sigma\left(
        \frac{x_i^2-x_{i+1}^2}{x_i^4}+
                       \frac{h^2(\omega+2/L)^2}{y^4}\right).
\]
The first fraction is at most $x_{i+1}^{-2}-x_i^{-2}$. Sum from $0$ to $J-1$ and multiply by $y^2$ to obtain a finite-grid test valid without continuity,
\begin{equation}\label{eq:gridtest}
    T_h y^2 a_h^2\le M^2\sigma
          \left(1-y^2+\frac{T_h h(\omega+2/L)^2}{2y^2}\right).
\end{equation}
Choose $T_h\to T$ as $h\downarrow0$. Stochastic continuity makes translations continuous in $L^2$ for bounded continuous cylinder functions, hence by density and stationarity for all square-integrable statistics. Thus $b_h\to b$. If $b>0$ pass to the limit, then take the infimum. For $b=0$ the claim is immediate.
\end{proof}

\begin{cor}\label{cor:rotation}
For stochastically continuous records suppose the correlations $C(t)$ of such statistics are within $\eta=o(1)$ uniformly on $t\ge0$ of
\begin{equation}\label{eq:rot}
              \exp((-\gamma+\I\omega)t).
\end{equation}
For fixed $\omega>0$ and $\gamma\downarrow0$, $\liminf\gamma M^2\Sigma\ge\omega^2$.
\end{cor}
\begin{proof}
We have $1-b\le\eta+\gamma(T+L)$ by averaging $1-\e^{-\gamma t}\le\gamma t$. Take $T=\sqrt{\gamma+\eta}/\gamma$, $L=\sqrt T$. Then $b\to1$ and $1-b\le(1+o(1))\gamma T$. Use \eqref{eq:ric}.
\end{proof}

The coefficient of $T$ in \eqref{eq:ric} is optimal. For a uniform Brownian rotation of drift $\omega$ and variance rate $2\gamma$, test its complex phase on both sides. Then $b=\e^{-\gamma T}[(1-\e^{-\gamma L})/(\gamma L)]^2$ and the cost is $\omega^2/\gamma$ by the drift likelihood. The choices of $T,L$ in the proof give asymptotic equality. The factor $M^2$ is necessary. Following Goel's partial occupancy construction \cite[Section 4.1]{goel}, use the rotation with probability $p$, otherwise a constant state, and multiply the phase statistics on the rotating component by $1/\sqrt p$, taking zero elsewhere. The correlation stays the same while the cost is multiplied by $p$.
\section{Joining independent pieces of an equilibrium path}\label{sec:pairs}

For the reference $X$ write $Y=g(X)$. Put $r=\lfloor n/2\rfloor$ and $s=n-r$ for $n\ge2$.

\subsection{Marks on a segment}

On $[a,b]$ start an auxiliary process at $a$ with a fresh law $\rho$. Its evolution can use the current base state $X$ and its jumps. The joint process is time-homogeneous Markov in the forward direction. The marks $h_r,h_s$ are functions of the terminal auxiliary state and $X_b$ with values in $[-1,1]$. For $r=s$ use a single mark.

\begin{definition}\label{def:invisible}
A mark $h_j$ satisfies the required cancellation if, conditionally on $X_a,X_b$ and the restrictions of $X$ to any finite collection of intervals of length at most $W$, it has mean zero whenever fewer than $j$ of those intervals meet $(a+W,b-W)$. The restrictions here are taken within $[a,b]$. The condition is required for every segment length, under the stationary initial law of $X$.
\end{definition}

Thus a mark is centered given both endpoints, and even given the entire base path for segments of length at most $2W$. By reversibility the same cancellation holds for the reflected procedure starting at the right endpoint.

\subsection{Cuts, pairs and a phase}

Place a unit-rate Poisson process of cuts on the whole line independently of $X$. Give the intervals alternating signs $-,+$, with a fair independent choice at the origin. Use the forward procedure on minus intervals and its reflection on plus intervals, taking left limits at reversed jumps for right continuity. Given the base path and signed cuts, draw the auxiliaries independently across intervals. At cuts use the right-hand state. Both limits enter the center weight below. This defines the baseline. Denote by $\mathcal C$ the cut times, the signs and the values of $X$ at the cuts. Conditional on $\mathcal C$ the pieces are independent Markov bridges with their auxiliary draws. Indeed, first fix the independent schedule and use deterministic-time conditioning on finite strings, then extend to all pieces by a monotone class. Measurable bridge laws at the random lengths are obtained by disintegrating the joint law of length, endpoints and the segment rescaled to $[0,1]$ in the c\`adl\`ag path space.

Pair each minus piece with the next plus piece. At their common cut $c$, called a center, write $x,x'$ for the two terminal auxiliary states in their respective orientations, each together with the common value $X_c$. Put
\begin{equation}\label{eq:pair}
      L(x,x')=\tfrac12\big(h_r(x)h_s(x')+h_s(x)h_r(x')\big).
\end{equation}
Independently draw a stationary phase on the circle with uniform marginal,
\begin{equation}\label{eq:phase}
          \dd\theta_t=\omega\dd t+\sqrt{2\gamma}\dd B_t
                                         \pmod {2\pi},\qquad H_t=\e^{\I\theta_t}.
\end{equation}
It satisfies \eqref{eq:rot}. For Theorem~\ref{th:main} take $A_t=\tfrac12\Re H_t$. Given $\mathcal C$ and the phase, change each pair's entire law by the density
\begin{equation}\label{eq:tilt}
                w_c=1+\alpha A_c L(x,x'),\qquad 0<\alpha\le 1/2 ,
\end{equation}
independently between pairs. Under the conditional baseline, marks on different pieces are independent and centered. Thus the tilt is normalized and preserves each piece's marginal. The readout $g$ and the joint law of $\mathcal C,H$ are unchanged.

The resulting record is stationary. Reading time backwards, exchanging the signs and negating the phase preserves the construction. In particular the observed law is time symmetric. This symmetry of the construction does not change which reversal is charged in \eqref{eq:intrinsic}.

\begin{figure}[ht]
\centering
\begingroup
\setlength{\unitlength}{1pt}\small
\begin{picture}(400,43)
\color{calm}
\multiput(0,12)(200,0){3}{\line(0,1){15}}
\multiput(0,19)(200,0){2}{\line(1,0){200}}
\color{sea}
\multiput(27,15)(100,0){4}{\rule{46pt}{8pt}}
\color{ink}
\multiput(45,32)(200,0){2}{\makebox(0,0){$\xrightarrow{\hspace{66pt}}$}}
\multiput(155,32)(200,0){2}{\makebox(0,0){$\xleftarrow{\hspace{66pt}}$}}
\multiput(100,19)(200,0){2}{\circle*{5}}
\put(100,32){\makebox(0,0){$c_1$}}
\put(300,32){\makebox(0,0){$c_2$}}
\put(50,4){\makebox(0,0){$-$}}
\put(150,4){\makebox(0,0){$+$}}
\put(250,4){\makebox(0,0){$-$}}
\put(350,4){\makebox(0,0){$+$}}
\end{picture}
\endgroup
\par\smallskip\small\raggedright
\refstepcounter{figure}\label{fig:pairs}
\textbf{Figure \thefigure.}\enspace Two neighboring pairs for $n=2$. Arrows give the direction of each auxiliary process. The bars show the interiors after trimming $W$ from both ends. A single center averages out. For $A_{c_1}A_{c_2}$ to contribute, the observations must reach all four bars.
\end{figure}

\subsection{What the observations reveal}

Let $\obs$ denote the changed observation law and $\base$ the original one. All comparisons below hold already for the full $X$ coordinate, before projection by $g$.

\begin{lemma}\label{lem:window}
The record satisfies \eqref{eq:windowbounds}. For the centered multiplier above it agrees with the reference on $2n-1$ windows of length at most $W$.
\end{lemma}
\begin{proof}
For the bounds let $A_c=A(c,U)$ with $A$ jointly measurable, $|A|\le1$ and $U$ drawn independently of the baseline. In a single window $[0,T]$ only centers inside it contribute to the density. At any exterior center one entire piece is unobserved and its mark is centered given $\mathcal C$. Given $\mathcal C,U$, the complete pairs at interior centers have independent density factors $w_c$. Each factor contributes at most $2\alpha^2$ to the sum of the two divergences since $(w-1)\log w\le 2(w-1)^2$ for $w\ge1/2$. The mean number of centers is $T/2$. Project to the window and then the observation to obtain the divergence bound.

If there are $N$ cuts, the product of factors for the interior centers is between $(1-\alpha)^N$ and $(1+\alpha)^N$. Average under the baseline conditionally on the observed window. The cut process is independent of the full baseline path of $X$, so the Poisson generating function gives both density bounds.

Now expand the product of weights for a bounded test on $m$ queried intervals. By Definition~\ref{def:invisible} and conditional independence given $\mathcal C$, each selected center requires $r+s=n$ intervals to contribute. One interval cannot hit the eligible interiors of two pieces because of the margins at both ends. Hence only products of at most $\lfloor m/n\rfloor$ factors $A_c$ enter. For $m<2n$ only linear terms can remain, and the phase has mean zero (Figure~\ref{fig:pairs}).
\end{proof}

For adaptive experiments use the specified paths and an independent random seed. Induct on the number $j$ of successive adaptive windows together with any $m-j$ fixed windows, with each adaptive start a measurable function only of the seed and previous adaptive answers. Round just the $j$th start upwards to a countable grid. For each possible rounded value, the preceding induction statement with one more fixed window gives the joint law on the corresponding event. As the mesh decreases, right continuity gives convergence of the readings at any finite list of offsets. These lists determine the law of the segment. Take full length $W$ and then restrict the data and apply $g$. Rounding uses right continuity of the underlying state, which need not survive a Borel readout.

\subsection{The coefficient of the first possible difference}

Take a bounded real statistic $F$ at $n$ distinct times in $[-d,d]$, and write $F_t$ for its translate. Expectations with subscript zero refer to the baseline. Given $\mathcal C$ and the phase, expansion of the product of tilts yields exactly
\begin{equation}\label{eq:linear}
     \E[F\mid\mathcal C,H]=\E_0[F\mid\mathcal C]
                      +\alpha\sum_c A_c b_c,\qquad
      b_c=\E_0[F L(x_{c-},x_c)\mid\mathcal C].
\end{equation}
Indeed two selected centers would need $2n$ readings in disjoint pieces. In the sum a contributing center must have readings on both sides and all $n$ readings in its pair. In particular at most one coefficient can be nonzero for a given schedule. It has absolute value at most $\|F\|_\infty$.

Define a finite signed measure $\nu_F=\E_0\sum_c b_c\delta_c$ on $[-d,d]$ and write
$\widehat\nu_F(\xi)=\int\e^{\I\xi u}\nu_F(\dd u)$. Then
\begin{equation}\label{eq:nu}
       \E[F_t\mid H]=\E_0F+\alpha\int A_{t+u}\nu_F(\dd u).
\end{equation}
The construction needs just one $n$-reading statistic $|F|\le1$ for which
\begin{equation}\label{eq:witnesses}
                \widehat\nu_F(\omega)\ne0 .
\end{equation}
Averaging translates of $F$ will recover the phase despite the unchanged marginal mean.
\section{Implementing the marks with positive rates}\label{sec:memory}

At the start of each piece draw a label in a standard Borel space and keep it until the next cut. It can specify a uniformly bounded number of auxiliary circles, independent of the main phase, with independent uniform starting points. In the direction of the piece they follow $\dd\phi_i=\xi_i\dd t+\sqrt2\dd B_t^i$ modulo $2\pi$, with independent Brownian motions. The label includes the drift vector $\xi$, with $\E|\xi|^2<\infty$.

Finally use a register with $N$ states starting uniformly and independently. Its row generator $Q$ can depend measurably on the current $X$, the label and the current auxiliary angles. We allow finitely many choices of $N$ selected by the label. We require the off-diagonal rates $q_{ij}$ to satisfy $c/N\le q_{ij}\le C/N$ for fixed $0<c<C$. In a fresh baseline piece, given the label, base and angle paths, the register probabilities $p_i$ stay between fixed positive multiples of $1/N$, since $c/N-Cp_i\le p_i'\le C/N-cp_i$ almost everywhere.

\begin{prop}\label{prop:upper}
With $A_c=\tfrac12\Re H_c$, fixed auxiliary dynamics as above and the cancellation of Definition~\ref{def:invisible}, the full state $(X,\text{sign},\text{auxiliary state},H)$ in the paired construction is stationary Markov with cost at most $\omega^2/\gamma+C_*$, where $C_*$ is independent of $\gamma,\alpha$.
\end{prop}

Appendix~\ref{app:implementation} proves the Markov property by factoring the finite-window density at each deterministic time.

\mysub{Obtaining an ordered integral.}
For $N=m+1$ take real column vectors $e_0=\one,e_1,\ldots,e_m$ orthonormal under the uniform law on the register. Write $\Pi=\one\one^\top/N$. For local coefficients $|\beta_i|\le1$ use
\begin{equation}\label{eq:register}
 Q=\Pi-I+\frac{\delta}{N}\sum_{i=1}^m\beta_i e_{i-1}e_i^\top .
\end{equation}
Rows sum to zero. Each row of the basis matrix has norm $\sqrt N$, so $0<\delta\le1/(2N)$ keeps the off-diagonal rates in $[1/(2N),3/(2N)]$ by Cauchy--Schwarz. Given the driving paths and label, the means $a_i$ of the $e_i$ satisfy $a_0=1$, $a_i(0)=0$ and $a_i'=-a_i+\delta\beta_i a_{i-1}$ for $i>0$. Iterating gives
\begin{equation}\label{eq:iterated}
 a_m(\ell)=\delta^m\!\!\int_{0<t_1<\cdots<t_m<\ell}
         \e^{-(\ell-t_1)}\prod_{i=1}^m\beta_i(t_i)\dd t_1\cdots\dd t_m .
\end{equation}
The rates stay positive even when the integrand changes sign.
\section{Exact agreement on whole observation windows}\label{sec:windows}

We construct the marks for Theorem~\ref{th:main}. In \eqref{eq:local} use a measurable $L^2(\pi)$ version of $k_x$, extending it by zero off $B$. For instance its coefficients in an orthonormal basis of bounded Borel functions are measurable kernel integrals. Gram--Schmidt on bounded simple functions suffices, with bounds depending on the index. Set the vector to zero also where their squared sum exceeds $M^2$. Choose $f$ measurable from $g$, with $|f|\le1$ and positive variance. Stochastic continuity and density give strong continuity of $P_t$ on $L^2(\pi)$. By reversibility and ergodicity it converges strongly to projection onto constants.

\subsection{A centered function of three states}

Set $K_a(x)=P_{a-\tau}k_x$ for $a>\tau$. For three times $u<v<w$, $a=v-u>\tau$, $b=w-v>\tau$, put
\begin{align}
  p(x,z)&=\langle K_a(x),K_b(z)\rangle,\qquad
  m(x,z)=\langle K_a(x), fK_b(z)\rangle,\notag\\
  R(u,v,w)&= p(X_u,X_w)f(X_v)-m(X_u,X_w) .
                             \label{eq:res}
\end{align}
Both functions on the first line depend on the two lags. By the Markov property and reversibility the triple law restricted to $X_u,X_w\in B$ has density $K_a(x)(y)K_b(z)(y)$ against $\pi(\dd x)\pi(\dd y)\pi(\dd z)$. Thus $R$ is bounded by $2M^2$ and is centered conditionally on the entire exterior of $(u,w)$. This formula avoids dividing by an endpoint density that could vanish.

Fix equal half-lengths $A>\tau$ and define
\[
              q(t)=\E_0[f(X_t)R(-A,0,A)] .
\]
This is real and even by reversibility. It is continuous by stochastic continuity and $L^2$ approximation, and vanishes outside $[-A,A]$. For $a=b=A$,
\begin{equation}\label{eq:qtest}
 q(0)=\int_{B^2}\!\left[p(x,z)\langle K_A(x),f^2 K_A(z)\rangle
                      - m(x,z)^2\right]\pi(\dd x)\pi(\dd z)
          \ \longrightarrow\ \pi(B)^2\var_\pi f>0
\end{equation}
as $A\to\infty$. Indeed $K_A(x)\to1$ in $L^2$ for almost every $x\in B$. The integrands are uniformly bounded. Choose one finite $A$ giving $q(0)>0$. 

\mysub{Two extensions.}
In fact it suffices to have the density on a middle set $C$, for $x\in B$ and lags in an open interval about $A$. Require measurable versions of the restricted $L^2$ vectors $K_a(x)$ of class $C^4$ in $a$, uniformly bounded through four derivatives there and the integral in \eqref{eq:qtest} to be positive at $A$. Use $L^2(\pi|_C)$ without renormalizing and multiply $R$ by $\one_C(X_v)$. Integrating the middle variable gives $pm-mp=0$ against any bounded endpoint test. The Markov property extends this to exterior tests. For instance a rate-one refresh from an atomless $\pi$ has transition $\e^{-a}\delta_x+(1-\e^{-a})\pi$. Take disjoint positive-mass sets $B,C$ with $f$ nonconstant on $C$. The restricted density is $1-\e^{-a}$.

Theorem~\ref{th:main} also holds for a countable product of independent references satisfying \eqref{eq:local} separately. A finite subproduct $U$ already has nonconstant conditional mean $\bar f(U)=\E[f(X)\mid U]$ by martingale convergence. It satisfies \eqref{eq:local} at a common lag by contraction and multiplication of densities. Form $R$ on $U$ with $\bar f$ but keep $f(X_t)$ in the test. Independence preserves exterior centering and $q$. Finite-coordinate approximation gives mixing. For infinitely many copies of the opening process the two-time law is singular relative to independent endpoint draws. The empirical mean across copies of $X_0X_t$ tends to $\e^{-t}$ in the first case and to zero in the second.

\subsection{Prescribing the locations of the triples}

For a piece of length $\ell$ in its direction of evolution take $j$ triples, $j=r$ or $s$, and let $m_0=3j+1$. The first position is a spacer. Write $0<t_1<\cdots<t_{m_0}<\ell$, set $t_{m_0+1}=\ell$ and put
\[
      \Delta_i=t_{i+1}-t_i,\qquad S=\ell-t_1=\sum_{i=1}^{m_0}\Delta_i .
\]
Here $\Delta_i$ denotes a time gap. Use nonnegative smooth functions $\psi_i$ of compact support in $(0,\infty)$, of integral one. Choose the supports for internal gaps in a sufficiently small neighborhood of $A$. Set
\begin{equation}\label{eq:kernelproduct}
      G=\prod_{i=1}^{m_0}\psi_i(\Delta_i)
                       \prod_{l=1}^j R(t_{3l-1},t_{3l},t_{3l+1}),
\end{equation}
understood as zero off the supports.

\begin{lemma}[Realization of a prescribed weight]\label{lem:filter}
There is a bounded mark in Section~\ref{sec:memory} with uniformly positive bounded register rates whose conditional expectation given the base segment is
\begin{equation}\label{eq:desire}
    b_j\int_{0<t_1<\cdots<t_{m_0}<\ell}
                           \e^S G\,\dd t_1\cdots\dd t_{m_0},\qquad b_j>0 .
\end{equation}
The constant may depend on all the choices of supports and functions. It is independent of $\alpha,\gamma$.
\end{lemma}

The proof in Appendix~\ref{app:gates} expands the weights into products of functions evaluated at the individual times. Extra angles with random drift implement Fourier factors in the successive gaps. A Gaussian sign identity separates the endpoint functions in \eqref{eq:res}. The finite register then integrates those products by \eqref{eq:iterated}. The auxiliary state in this argument can include a general random label. Section~\ref{sec:finite} explains a finite alternative for point observations.

For a large spacing $D$, take $\psi_1$ supported inside $(W+1,W+2)$. Choose the other gap supports narrowly around $A,A$ inside each triple, around $D-2A$ between triples and around $D-A$ for the last gap to the center. In the forward procedure, the nominal midpoints measured backwards from its end are $D,2D,\ldots,jD$. Take $D-2A>W$ with slack and keep all inter-triple gaps and the final gap strictly greater than $W$ throughout the supports.

Definition~\ref{def:invisible} now follows from \eqref{eq:desire}. Each query interval meets the interior of at most one triple. Every triple lies more than $W$ from \emph{both} ends of its piece. The initial spacer ensures this also at the outer end. Thus even across different pieces a query can meet at most one triple interior. An unqueried interior therefore remains under the stated count restriction. For fixed integration times take the first such triple. Test against any bounded function of the endpoints and queries. All factors except the chosen residual are measurable on its exterior, so its conditional centering gives zero. Bounded Fubini then integrates this assertion over the ordered times.

\subsection{Survival after the positions of the cuts are forgotten}\label{sec:survive}

To prove \eqref{eq:witnesses} we must average over all cuts. Use $r$ triples to the left of a center and $s$ to its right with nominal offsets
\begin{equation}\label{eq:layout}
               d_1,\ldots,d_n=-rD,\ldots,-D,\ D,\ldots,sD .
\end{equation}
The central gap is twice the other gaps. For bounded shifts $c_1=0,c_2,\ldots,c_n$ choose $F=\prod_i f(X_{d_i+c_i})$. The shifts will be fixed before taking $D$ large.

By conditioning on $\mathcal C$, $\widehat\nu_F(\lambda)=\E_0\sum_c\e^{\I\lambda c}F L_c$, where $L_c$ denotes \eqref{eq:pair} and the sum is over centers between the extreme readings. Integrate an inserted center at $z$ with measure $\dd z/2$ by the fair sign. Its neighboring gaps are independent mean-one exponentials, independent of $X$. This Poisson rule follows by integrating out one uniform point given the count in a finite interval, summing over counts and increasing the interval.

Given the path of $X$ and the schedule, average the independent auxiliary draws by \eqref{eq:desire}. Change variables to successive gaps with unit Jacobian. In coordinates relative to the center, once the gaps have been specified the integrand no longer depends on the length $\ell$ of that piece except for the condition $\ell>S$. Hence
\[
                      \int_S^\infty \e^{-\ell}\e^S\dd\ell=1 .
\]
The initial spacer gap integrates to one without shifting any triple relative to its center. Thus, apart from positive constants, this coefficient is an average over independent gaps with densities $\psi_i$ of the integrals
\begin{equation}\label{eq:translated}
     \int_{\RR}\e^{\I\lambda z}
        \E_0\!\left[F\prod_{i=1}^{n}R(z+u_i,z+v_i,z+w_i)\right]\dd z ,
\end{equation}
where $(u_i,v_i,w_i)$ are the ordered triples in ordinary time relative to the center. On the right piece \eqref{eq:res} has the same form in either orientation by symmetry of its inner products.

Only configurations with one reading strictly inside each triple can contribute, by conditional centering. This also justifies integrating over all $z$ in \eqref{eq:translated}. The other orientation in \eqref{eq:pair} gives the same expression when $r=s$. When $s=r+1$ its unique gap of size $2D$ is at a different index. It gives zero for sufficiently large $D$, since a common translation cannot compensate for that gap difference with bounded shifts and bounded triple lengths.

First use the exact nominal offsets $(d_i-A,d_i,d_i+A)$. The first reading restricts $z$ to $[-A,A]$. As $D$ tends to infinity, \eqref{eq:translated} tends to
\begin{equation}\label{eq:jlambda}
        J_\lambda(c_2,\ldots,c_n)
             =\int_{\RR}\e^{\I\lambda z}q(z)
                                \prod_{i=2}^n q(z-c_i)\dd z .
\end{equation}
For fixed $z$, the expected product of the $n$ bounded functions of separated blocks tends to the product of their expectations. To verify this, condition at the end of the penultimate block and apply strong $L^2$ convergence of $P_t$ to the conditional expectation at the start of the last block. The error in the full product tends to zero by boundedness. Iterate and use dominated convergence in $z$.

For each real $\lambda$ the function in \eqref{eq:jlambda} is not identically zero. Indeed its Fourier transform in $c_2,\ldots,c_n$, with positive exponential convention, is
\[
       \widehat q\Big(\lambda+\sum_{i=2}^n\xi_i\Big)
                                    \prod_{i=2}^n \widehat q(-\xi_i).
\]
Since $q$ is nonzero and compactly supported, its Fourier transform is entire and its real zeros are isolated. We can avoid all these zeros at once. Here $n\ge2$ is essential. Choose shifts giving a nonzero value at $\lambda=\omega$ and then take $D$ sufficiently large.

Finally the integral \eqref{eq:translated} is continuous in all the gaps near the chosen configuration. For bounded measurable functions of the base state, also with values in a separable Hilbert space, mean square continuity follows by approximating in the fixed marginal by continuous functions. The vectors in \eqref{eq:res} vary continuously in the lags, uniformly in the endpoint states, by the derivative bounds in Appendix~\ref{app:gates}. All terms are bounded and the first reading restricts $z$ to a common compact interval. This proves continuity by dominated convergence. A sufficiently narrow average thus remains nonzero. The factors $b_r b_s$ need only be positive. This proves \eqref{eq:witnesses} and completes the window construction.
\section{Recovering the rotating phase}\label{sec:decode}

Ergodicity and reversibility give mixing of $X$ by strong convergence of $P_t$ to the projection on constants. The Markov property extends mixing from pairs of states to separated windows, then approximation to the full path.

Under the baseline $\mathcal C$ is a mixing factor of $X$ and the independent sign process. For $\gamma>0$ the independent phase is mixing by its Fourier series. The tilt preserves this joint law. A pair can meet two windows with gap $u$ only if the gap contains at most one cut, with probability at most $(1+u)\e^{-u}$. Given $\mathcal C$ and the phase, the two windows are independent on the complementary set of schedules. Their conditional means are translates of functions of the mixing data. This proves mixing of the entire changed process for positive $\gamma$.

\begin{lemma}\label{lem:dec}
Take $F$ as in \eqref{eq:witnesses}. For $L_0$ a whole number of periods $2\pi/\omega$, take $I^+=[d,d+L_0]$, $I^-=-I^+$ and
\begin{equation}\label{eq:decoder}
      \widehat H^\pm_t=\frac{4}{\alpha L_0\widehat\nu_F(\omega)}
                   \int_{I^\pm}\e^{-\I\omega u}F_{t+u}\dd u .
\end{equation}
For $A=\Re H/2$, as $\alpha^2 L_0\to\infty$ and $\gamma L_0\to0$,
\[
             \|\widehat H^\pm_t-H_t\|_4\longrightarrow0 .
\]
\end{lemma}
\begin{proof}
The Riemann sums converge in $L^4$ by stochastic continuity and approximation by bounded continuous functions in the fixed marginal of a list. Choose a subsequence at zero with summable successive $L^2$ differences for both signs. Each squared difference expands into terms using at most $2n$ readings, so the same summability holds under every law matching those lists. At each fixed translate the successive differences are therefore absolutely summable almost surely. Use the translated limit, assigning zero on failure. Split the integral by \eqref{eq:linear} into fluctuations about the conditional mean, the baseline conditional mean and the response.

\mysub{The two noise terms.}
Before normalization both integrals have fourth moments $O(L_0^2)$. For the conditional fluctuation in \eqref{eq:linear}, order the four integration variables $t_1\le t_2\le t_3\le t_4$. The conditional expectation of the product vanishes if either extreme window shares no pair with the others. For each of the two edge gaps $v=t_2-t_1,t_4-t_3$, sharing requires at most one cut in the intervening gap of length $(v-2d)_+$. The gaps are disjoint. Averaging over the schedule thus bounds the absolute expectation by a constant times
\[
       p(t_2-t_1)p(t_4-t_3),\qquad
           p(v)=(1+(v-2d)_+)\e^{-(v-2d)_+} .
\]
Integrating the extreme variables costs a bounded factor, leaving $O(L_0^2)$.

For the baseline term, conditional $L^4$ contraction reduces the claim to the integral of $F_t$ under the reference. In the ordered expansion of the fourth power of its modulus, fix $t_2,t_3$. Split each extreme variable into a near part within $2d$ of its neighbor and a far part. Each near part costs a bounded factor. For $t_1<t_2-2d$, integrate the first factor conditionally on $X_{t_2-d}$. By reversibility the result up to a scalar of modulus one has the form
\[
                   \int_I \e^{\pm\I\omega v} P_v f_1\,\dd v
\]
for an interval $I\subset[0,\infty)$ and $\|f_1\|_2\le1$, by conditioning first at $t_1+d$. Its $L^2$ norm is at most $2/\omega$ by the spectral theorem. The right extreme has the same bound using $X_{t_3+d}$. When both are far, conditional independence given the middle path allows both replacements, and Cauchy--Schwarz bounds the result. When only one is far, all remaining variables are on the other side of its conditioning time. This proves a uniform bound after integrating the extreme variables, hence the claimed fourth moment estimate.

After normalization both fourth moments are $O((\alpha^2 L_0)^{-2})=o(1)$.

\mysub{The response.}
In the remaining term of \eqref{eq:linear} replace $H_c$ at each contributing center by $H_t\e^{\I\omega(c-t)}$. Since the selected centers depend only on $\mathcal C$, the squared error in this replacement at a fixed center has expectation
\[
            2(1-\e^{-\gamma|c-t|})\le2\gamma|c-t|.
\]
There is at most one contributing center for each translate, $|c-t|\le L_0+2d$, and $\alpha$ cancels. Hence the mean square cost in \eqref{eq:decoder} is $O(\gamma(L_0+d))$.

After replacement the response divided by $\alpha$ is a sum of two terms with factors $H_t\e^{\I\omega u}$ and $\overline H_t\e^{-\I\omega u}$. Their bounded coefficients are translates of functions of $\mathcal C$, since the offset of a contributing center is measured from $t+u$. Replacing each coefficient by its mean contributes $o_{L_0}(1)$ in mean square. Indeed the covariance of its centered translates tends to zero by mixing, and the Ces\`aro average of its absolute value bounds the harmonic averaging error up to a constant. The coefficients do not involve $\alpha$ or $\gamma$. By \eqref{eq:nu} the mean coefficient of $H_t\e^{\I\omega u}$ is $\widehat\nu_F(\omega)/4$. The conjugate term integrates to zero over full periods in \eqref{eq:decoder}. This leaves exactly $H_t$. The normalized response is bounded by a fixed constant because at most one center contributes per translate. Thus its $L^2$ convergence implies $L^4$ convergence.
\end{proof}

In particular take $L_0$ of order $1/(\alpha\sqrt\gamma)$ rounded up to whole periods. Both conditions hold when $\gamma=o(\alpha^2)$.
\subsection{What the second and fourth moments determine}\label{sec:orders}

For any competitor matching $2n$-point laws the raw statistics \eqref{eq:decoder} have the same second moments and cross-correlations at all lags. Indeed each summand for a product of two Riemann sums uses at most $2n$ readings. The output is stochastically continuous since pair laws agree. In the constructed law write $\xi=\max_\pm\|\widehat H_t^\pm-H_t\|_2=o(1)$. Then $\widehat H_t^\pm/(1+\xi)$ have $L^2$ norm at most one, their correlations differ from \eqref{eq:rot} by $O(\xi)$ uniformly by Cauchy--Schwarz, and their absolute values are at most
\[
                    M=\frac4{\alpha|\widehat\nu_F(\omega)|}.
\]
The norm and correlation bounds transfer to the competitor. No coupling with $H$ is required there. Corollary~\ref{cor:rotation} yields $\liminf\gamma M^2\Sigma_{2n,0}\ge\omega^2$, so $c=|\widehat\nu_F(\omega)|^2/32$ works eventually in \eqref{eq:orders}.

With $4n$ readings we can remove the loss $M^2$. By Lemma~\ref{lem:dec}, $\E(|\widehat H_t^\pm|^2-1)^2=o(1)$, and this fourth-moment statement transfers as well. Projecting $\widehat H_t^\pm$ onto the unit disk changes each by $o(1)$ in $L^2$ under every competitor, since $(|z|-1)_+^2\le(|z|^2-1)^2$. The projected correlations therefore differ from \eqref{eq:rot} by $o(1)$ uniformly in the lag and competitor. Apply Corollary~\ref{cor:rotation} with $M=1$ and use Proposition~\ref{prop:upper} for the matching upper bound.

\mysub{Why fewer than four blocks cannot suffice.}
On fewer than $4n$ windows at most three centers can contribute to a term of the expanded density, by Lemma~\ref{lem:window}. Consider a different law. With probability $\alpha^2$ for the entire record take amplitude $1/2$ and multiplier $\Re H$, otherwise take equilibrium. Appendix~\ref{app:implementation} applies since the active weights are in $[1/2,3/2]$. Common rotation by $\pi$ kills odd products. For both laws the phase-averaged coefficient of $L_cL_{c'}$ for distinct centers is
\[
              \frac{\alpha^2}{8}\e^{-\gamma|c-c'|}
                                      \cos\!\big(\omega(c-c')\big),
\]
where $L_c$ denotes \eqref{eq:pair} at $c$. Thus all data below $4n$ windows agree. Taking a disjoint union of the two Markov realizations gives cost at most $\alpha^2(\omega^2/\gamma+C_*)$. Together with the exact cancellations this proves \eqref{eq:orders}. The cheaper competitor need not be ergodic.
\subsection{A single mixing law with infinite cost}\label{sec:limits}

Fix $\alpha$ and the same marks. Take weights $\beta_j$ proportional to $2^{-j^2}$ for $j\ge1$, summing to one. In \eqref{eq:tilt} replace the multiplier by
\[
                   A_t=\tfrac12\sum_{j\ge1}\beta_j\Re H_t^{(j)}
\]
with independent uniform phases of frequency $\omega$ and positive dampings $\gamma_j$ to be chosen. The series converges uniformly and is centered, so (i) and (ii) of Theorem~\ref{th:main} persist. The driving process is mixing by approximation by finite-coordinate functions. The conditional independence argument in Section~\ref{sec:decode} proves mixing of the output. Formula \eqref{eq:full} factors with this same phase law in the reference, so the Markov realization still exists.

For each $j$ divide \eqref{eq:decoder} by $\beta_j$. Choose its length $L_j$ and then $\gamma_j$ inductively. The response from earlier phases in \eqref{eq:linear} is a bounded mixing function of those phases and the cut data. Its harmonic average tends to zero in $L^2$ by the covariance argument in Lemma~\ref{lem:dec}. Choose $L_j$ in whole periods so large that the two earlier-phase averages have $L^2$ norms at most $1/j$ after normalization, and $\alpha^2\beta_j^2 L_j\ge j^2$. The two noise terms are then $O(1/j)$ in $L^2$. Later phases contribute at most $C\sum_{i>j}\beta_i/\beta_j=o(1)$. Now take $0<\gamma_j\le1/(j^2 L_j)$. In the $j$th response the weight cancels and the last part of Lemma~\ref{lem:dec} gives $L^2$ error tending to zero. 

Divide both estimates by $1+\xi_j$, with $\xi_j=o(1)$ their larger $L^2$ error. All $2n$-point competitors preserve their second moments and correlations. For $M_j=4/(\alpha\beta_j|\widehat\nu_F(\omega)|)$ we have $\gamma_j M_j^2=O(j^{-4})$. Corollary~\ref{cor:rotation} forces $\Sigma_{2n,0}=\infty$. This completes Theorem~\ref{th:main}.

The mixing here is for fixed statistics only. At any separation $t\ge0$, the supremum of $|\Prb(A\cap B)-\Prb(A)\Prb(B)|$ over past and future events is $1/4$. Take the positive-real-part events of the two estimates, multiplying the future one by $\e^{-\I\omega t}$. Since $\gamma_j t\to0$ both estimates approach the same $H_0^{(j)}$ in mean square. Its uniform angle puts no mass on the dividing line, so both events approach the same half-circle event in probability.
\section{Finite chains distinguish points from intervals}\label{sec:finite}

Suppose $X$ is an irreducible reversible chain on a finite state space and the observation is nonconstant. The distinction between $W=0$ and $W>0$ is sharp.

\begin{prop}\label{prop:finite}
For $W=0$ there are records satisfying \textup{(i)--(iii)} of Theorem~\ref{th:main} with finite hidden continuous-time Markov realizations. With $d$ reference states and $M$ phase sites as below these use at most $4d(n+1)M$ states. For $W>0$, two stationary finite-state continuous-time Markov chains with identical readout laws on one interval of length $W$ have identical full readout laws.
\end{prop}

\begin{proof}
For the second assertion we use the analytic continuation argument of Gladden \cite[Section 7.3]{gladden}. For each word the probability is a matrix product of readout projections and matrix exponentials in the successive positive gaps, hence is real analytic on the connected positive orthant. Agreement whenever the sum of the gaps is below $W$ gives identity throughout.

\mysub{A finite register for point observations.}
We construct new records. As in the telegraph construction of Cao and Xiao \cite[Section 2]{cao}, inserting a reading opens a path between modes. Here we place the coupling on one observable edge and use the register inside the paired construction. Choose neighbors $a,b$ with $g(a)\ne g(b)$, write $v_x$ for a coordinate vector of the base space, and take
\[
 A=v_a(v_a+v_b)^\top,\qquad B=(v_a-v_b)v_a^\top .
\]
Thus $AB=0$ but $A D B=v_av_a^\top$ for the projection $D$ onto the letter $g(a)$. One reading can interrupt an exact cancellation.

For type $j\in\{r,s\}$ use $N=2j+1$ register states with the orthonormal basis of Section~\ref{sec:memory}. Let $Q$ be the base generator, and $\Lambda$ larger than every exit rate. In the direction of a piece the joint generator on base and register is
\[
 Q\otimes\Pi-\Lambda I\otimes(I-\Pi)
     +\sum_{i=1}^{2j}\delta_i T_i\otimes e_{i-1}e_i^\top/N ,
 \qquad T_{2l-1}=A,\quad T_{2l}=B .
\]
The perturbation kills functions of the base alone. Before perturbation, all off-diagonal entries within a base state $x$ are $(\Lambda+Q_{xx})/N$, and each jump to $y$ has rates $Q_{xy}/N$. These positive entries cover the perturbation's support off the diagonal, so small $\delta_i>0$ suffice. Start uniformly and take terminal mark $e_{2j}/\|e_{2j}\|_\infty$. As in Appendix~\ref{app:gates}, choose a fair type when $r\ne s$ and set the unused mark to zero.

In the basis $e_i$, the uniform initial row selects mode zero. To reach the terminal mode one must use the $2j$ successive blocks $\delta_i T_i$ at ordered times, by the expansion of the matrix exponential in the perturbation. Between blocks the base evolution is $\exp(tQ)$ in mode zero and $\exp(-\Lambda t)I$ in each higher mode. Readings insert diagonal matrices in every mode. Each consecutive $A,B$ therefore needs an intervening reading, even with both endpoints specified. This proves exact cancellation below $j$.

With $j$ insertions of $D$ all surviving products are nonnegative, and the integral is strictly positive for distinct interior readings and terminal base state $a$. Indeed there is positive volume for one reading inside each block pair, and the initial transition to $a$ is positive. Take $F$ to be the product of $n$ such indicators at distinct times in $(-\pi/(2\omega),\pi/(2\omega))$. The cut schedules separating $r$ from $s$ readings at a center with base state $a$ and no further cut among them give positive coefficients in \eqref{eq:linear}. All other coefficients are nonnegative. The cosine is positive throughout this span, giving \eqref{eq:witnesses}.

For the joint generator $G$, use $G_{xx}-Q_{xx}I$ between base jumps and $K_{xy}=G_{xy}/Q_{xy}$ at a jump $x\to y$ with $Q_{xy}>0$. In Appendix~\ref{app:implementation}, refresh the register uniformly within its type at each base jump. This reference is reversible by detailed balance. In \eqref{eq:locallikelihood} count only register jumps with unchanged base and add $\log(NK_{xy}(u,v))$ once per base jump, including $u=v$. The updates restart the conditional register bounds uniformly, the added logs are bounded and the mean jump count is finite per unit time. Thus the same Markov and cost proof applies.

\mysub{Replacing the phase.}
Following Goel \cite[Section 4.1]{goel}, for $\gamma>0$ take a uniform cycle of $M\ge4$ states with angular step $\beta=2\pi/M$ and nearest-neighbor rates
\[
         q_\pm=\tfrac12\left(\frac{\gamma}{1-\cos\beta}
                                 \ \pm\ \frac{\omega}{\sin\beta}\right).
\]
Choose $M$ so large that $u=(\omega/\gamma)\tan(\beta/2)<1$ and let $M\gamma\to\infty$ as $\gamma\downarrow0$. The first harmonic still satisfies \eqref{eq:rot} by the generator action. Negation of phase conjugates the reverse, and the phase cost is
\begin{equation}\label{eq:cycle}
   (q_+-q_-)\log(q_+/q_-)
        =\frac{\omega^2}{\gamma}\sec^2(\beta/2)
                              \frac{\operatorname{arctanh}u}{u}.
\end{equation}
The last two factors tend to one. The decoder only uses \eqref{eq:rot}, the uniform phase mean and independence from the cut data. The product calculation through degree three still holds because no nonzero harmonic of order at most three is constant on this cycle. The likelihood proof in Appendix~\ref{app:implementation} works verbatim with the phase contribution replaced by \eqref{eq:cycle}. The resulting stationary Markov process on a finite set has c\`adl\`ag paths and thus is a continuous-time Markov chain. The two signs, a single phase shared across cuts and at most $(2r+1)+(2s+1)$ register states per base state give the asserted size.
\end{proof}

Two exact calculations check this construction at $\alpha=1/2$ with four phase sites. For the binary chain of unit flip rate, $n=2$ gives $48$ hidden states. For a three-state chain with a non-Markov binary readout, $n=3$ gives $192$. In each case the record agrees with equilibrium through $2n-1$ readings and with the mixture of Section~\ref{sec:orders} through $4n-1$, at arbitrary gaps. Nonzero Taylor coefficients separate the respective laws at $2n$ and $4n$ readings.
\section{Large cost with a fixed mixing rate}\label{sec:fast}

The preceding phase becomes arbitrarily persistent. Is slow mixing essential? For a finite equilibrium reference we can use increasingly precise jump times in place of a slowly diffusing phase. The resulting examples have a common exponential bound even for events chosen anew at each separation.

\begin{theorem}[Rapid mixing]\label{th:fast}
Let $X$ be any irreducible reversible continuous-time Markov chain on a finite set and $g$ any nonconstant observation. For $k\ge1$, $W>0$ and $0<\alpha\le1/2$, there are time-symmetric stationary alternatives $\obs_\Omega$ obeying \eqref{eq:windowbounds}, agreeing with equilibrium on every choice of $k$ intervals of length at most $W$ even adaptively, and differing at some $k+1$ points. They satisfy
\begin{equation}\label{eq:fast}
        c\alpha\Omega^2\le \Sigma_{k+1,W}(\obs_\Omega)
                  \le \Sigma(\obs_\Omega)\le C\alpha\Omega^2
\end{equation}
when $\alpha\Omega^2$ is sufficiently large. The constants may depend on the chain, the readout, $k$ and $W$. There is also a single such alternative with $\Sigma_{k+1,W}=\infty$. All the displayed realizations satisfy, for past events $A$ through time zero of positive probability and future events $B$ from time $t\ge0$ onwards,
\[
                |\Prb(B\mid A)-\Prb(B)|\le(1-\epsilon)^{\lfloor t\rfloor}
\]
for a common $\epsilon>0$ independent of $\alpha,\Omega$. This includes the observed processes.
\end{theorem}

Thus the first additional \emph{interval} can change the compatible cost from zero to an arbitrarily large value. The matching order in \eqref{eq:fast} holds even as $\alpha$ tends to zero. The $k+1$ point readings give a discrepancy. The lower bound uses the positions of observed jumps, accessible from entire intervals.

\subsection{Using the time of a jump}

Write $r_x$ for the total jump rate from $x$ and $R=\max r_x$. Choose neighboring states $a,b$ with $g(a)\ne g(b)$, possible by connectivity. Here set $n=k+1$, $r=\lfloor n/2\rfloor$ and $s=n-r$. Use the pairs of Section~\ref{sec:pairs} with $A_c=1$ and no main phase.

Fix $h=\min(1,W/2)$ and $D>W+8$. Let $\psi$ be a smooth nonnegative even probability density supported in $(-h/2,h/2)$ with nonnegative Fourier transform. Take the convolution of a smooth probability density supported in $(-h/4,h/4)$ with its reflection. For $j=r,s$ set
\[
     \chi_j(y)=\psi(y-(j+1)D),\qquad \nu_j=\Omega/j,\qquad
     f_\nu(v)=\frac1\nu\frac{\dd}{\dd v}\big(\psi(v)\cos(\nu v)\big).
\]
Take $\Omega\ge s$. Each $f_\nu$ has integral zero and a uniform bound.

In the direction of the procedure on a piece of length $\ell$, consider the final time span of length $y$. Let $E_j(y)$ mean that there are exactly $j$ jumps there, all along the edge $\{a,b\}$. List their distances from the terminal time as $0<x_1<\cdots<x_j<y$. Use a mark whose mean conditional on $X$ is
\begin{equation}\label{eq:jumpmark}
 b_j\mathbf1_{\{X_\ell=a\}}\int_0^\ell
 \chi_j(y)\mathbf1_{E_j(y)}
 \exp\!\left(\int_{\ell-y}^{\ell}(r_{X_v}-R)\dd v\right)
             \prod_{p=1}^j f_{\nu_j}(x_p-pD)\,\dd y ,
\end{equation}
with constants $b_j>0$ independent of $\Omega$. In the conditional mean the terminal state $X_\ell$ is available at the cut.

Every nonzero integrand has one jump in each of the boxes $|x_p-pD|<h/2$. The boxes are more than $W$ apart and more than $W$ from either end. The exponential in \eqref{eq:jumpmark} cancels the state-dependent holding factors of the path density, leaving $\e^{-Ry}$ times the product of edge rates. Thus if a box is unqueried, integrating its jump location gives zero, with the states and path outside the box held fixed. This proves the required cancellation, including conditioning on both endpoints. Time symmetry and the two likelihood estimates follow as before.

\subsection{Positive rates and a uniform mixing estimate}

Use $N=j+2$ and the basis of \eqref{eq:register}. Between base jumps use the generator $Q$ below. At a base jump from $x$ to $x'$ update the register by the stochastic matrix $K$.
\begin{align*}
 Q&=-(1+R-r_x)(I-\Pi)+\delta B_0 e_0e_1^\top/N,\\
 K&=\Pi+\mathbf1_{\{\{x,x'\}=\{a,b\}\}}
                  \delta\sum_{i=1}^j B_i e_i e_{i+1}^\top/N .
\end{align*}
For $|B_i|\le1$ take $\delta=1/[2(s+1)]$. Orthogonality gives $\sum_{i=1}^{N-1}e_i(u)^2=N-1$ at each state $u$. Thus $\delta\|e_1\|_\infty\le1/2$ and Cauchy--Schwarz gives $\delta\sum_{i=1}^j|e_i(u)e_{i+1}(v)|\le1/2$. Every entry of $K$ lies between $1/(2N)$ and $3/(2N)$, and off-diagonal rates of $Q$ have uniform positive bounds. The same bounds $[1/2,3/2]$ on the density relative to uniform hold for the conditional register distribution throughout. Indeed between jumps its $l$th probability has derivative
$-(1+R-r_x)(p_l-1/N)+\delta B_0(e_1)_l/N$, and each jump averages rows of $K$.

The input into coordinate 1 at time $\ell-y$ can contribute to coordinate $j+1$ only when $E_j(y)$ occurs. Each permitted jump transfers the current coordinate $i$ to $i+1$ with factor $\delta B_i$ and erases the old value. Thus the conditional mean of $e_{j+1}$ is
\[
   \delta^{j+1}\int_0^\ell \exp\!\left(-\int_{\ell-y}^\ell(1+R-r_{X_v})\dd v\right)
        \mathbf1_{E_j(y)} B_0(\ell-y)
                       \prod_{i=1}^j B_i(\ell-x_{j+1-i})\,\dd y .
\]
Use Fourier inversion on the separate variables in
\[
           \e^{2y}\chi_j(y)\prod_{p=1}^j \e^{x_p} f_{\nu_j}(x_p-pD).
\]
By the product rule the $x_p$ transforms are translates by $\pm\nu_j$ of fixed rapidly decreasing functions with bounded coefficients, summed over the two signs. Sample from the sum of their translated absolute envelopes. Its mass is independent of $\Omega$ and its normalized second moment is $O(1+\Omega^2)$. As in \eqref{eq:fourierrep} this gives bounded coefficients up to a fixed scale.

Use one circle per variable. Assign the $y$ circle to $B_0$ and the $x_{j+1-i}$ circle to $B_i$ at every jump, evaluating \emph{all} entries. Use negative angle exponentials there and the positive sum of angles with the coefficient at the terminal time. The resulting oscillations have damping $\exp(-y-\sum_p x_p)$ which, with the register damping and Fourier weights, gives \eqref{eq:jumpmark}. Use the real factors and fair types of Appendix~\ref{app:gates} and multiply the normalized terminal mark by the terminal indicator.

Use the uniform refresh reference of Section~\ref{sec:finite} at base jumps. The additional log ratio for a simultaneous update is $\log[K_{il}(x,x')/K_{li}(x',x)]$, including $i=l$. Its absolute value is bounded, and the expected base jump count per unit length is at most $R$ by the unchanged single-piece laws. Thus the realization is Markov with cost $O(1+\Omega^2)$.

The stationary law $m$ is at most $3/2$ times the product of $\pi$, fair sign and fresh auxiliary law. At lag one retain one cut for opposite signs and two for equal signs. Each sign pair with its schedule has mass at least $1/(4\e)$. First average exterior weights given $\mathcal C$ as in Appendix~\ref{app:implementation}. The sole possible interior weight is at least $1/4$, also in the variants below. Now given base path and schedule, the baseline endpoint auxiliaries are independent with laws at least half the fresh law. Hence
\[
      m(\dd z)P_1(z,\dd z')\ge\epsilon m(\dd z)m(\dd z'),\qquad
        \epsilon=\frac{1}{36\e}\min_{x,y}\frac{P^X_1(x,y)}{\pi(y)}>0 .
\]
The normalized remainder after subtracting $\epsilon m$ preserves $m$. Iteration and the Markov property give the claimed mixing bound.

\subsection{The measured correlation}

Use $r$ intervals of radius $h$ centered at $-pD$, $1\le p\le r$, and $s$ intervals of the same radius at $t+pD$, $1\le p\le s$, where $t\ge0$. Each statistic is zero unless every one of its own intervals contains exactly one observed jump. If the respective jump times are $u_p,v_p$, take
\[
                 D^-_0=\exp\!\Big(-\I\nu_r\sum_p u_p\Big),
       \qquad D^+_t=\exp\!\Big(-\I\nu_s\sum_p(v_p-t)\Big).
\]
The times and the jump-count test can be read from dyadic subdivisions of each interval, with a default value on failure of the defining limits. Hence these statistics apply also to any competing output with the same laws on $n$ intervals. Its stochastic continuity follows from the pair laws.

Write $C_\Omega(t)=\E[\overline{D^-_0}D^+_t]$, and $C_\Omega^0$ for the reference counterpart. Define
\[
   B_j(z)=\left(\int_{z-h}^{z+h}\e^{-\I\nu_j v}f_{\nu_j}(v)\dd v\right)^j ,
   \qquad G(z)=\int_{z-h}^{z+h}\psi(v)\dd v .
\]
We claim that for some $c_*>0$ independent of $\Omega$,
\begin{equation}\label{eq:fastsignal}
 C_\Omega(t)-C_\Omega^0(t)
       =\alpha c_*\e^{\I\Omega t-\I\Omega D(n+2)/2}(B_r*B_s)(t).
\end{equation}

Indeed only one center can contribute to the expansion, since every selected center requires $n$ different intervals. In increasing order each slot must match its own query. The swapped orientation for $r<s$ cannot fit, since the gap $2D+t$ between queries $r$ and $r+1$ would have to match a gap $D$ between consecutive slots on the same side, to within $3h$. A contributing center $c$ has $|c|\le3h/2$ and $|t-c|\le3h/2$. All query intervals are then inside the corresponding final spans. Every jump there is observed because the two states have different readings.

Insert the center with measure $\dd c/2$, as in Section~\ref{sec:survive}. The base state there must be $a$. Its two outward paths are independent chains from $a$ by reversibility. For a side of type $j$ write $q^{(j)}$ for the product of the $j$ alternating transition rates starting at $a$. The path density and the weighting in \eqref{eq:jumpmark} supply $q^{(j)}\e^{-Ry}$ against ordered jump locations. The adjacent unobserved cut is farther than $y$ with probability $\e^{-y}$. Thus with
\[
            c_j'=b_j q^{(j)}\int\chi_j(y)\e^{-(1+R)y}\dd y
\]
we have $c_*=\pi(a)c_r'c_s'/2$ if $r=s$, and half that value otherwise. On the left $u_p=c-x_p$, and on the right $v_p=c+x_p$ in the respective coordinate systems. The center phases cancel, leaving $\e^{\I\Omega t}$. The nominal locations $pD$ give the second exponential in \eqref{eq:fastsignal}. The integrals over the matched jumps give $B_r(c)B_s(t-c)$. This proves the claim.

Take $L=h/8$, $T=2L$ and $\omega=\Omega$ in \eqref{eq:double}. The corresponding reference integral has modulus at most $4/(\Omega L)^2$. Indeed conditioning at the two ends of the gap gives the spectral representation of $C_\Omega^0$ for the reversible semigroup of $X$. The two endpoint functions have norm at most one and each exponential $\e^{-ut}$, $u\ge0$, acquires the factor
\[
             \e^{-2Lu}\left(\frac{1-\e^{-L(u+\I\Omega)}}{L(u+\I\Omega)}\right)^2 .
\]
In the other term, uniformly in $z$,
\[
               B_j(z)=(\I G(z)/2)^j+O(1/\Omega).
\]
Indeed $f_\nu=-\psi\sin(\nu v)+\psi'\cos(\nu v)/\nu$, and integration by parts bounds the remaining frequency $2\nu$ integral uniformly over subintervals. All functions are supported on $[-3h/2,3h/2]$, and $G=1$ for $|z|\le h/2$. Thus the phase in \eqref{eq:fastsignal} cancels the averaging phase up to a constant. The modulus in \eqref{eq:double} is
\[
       \frac{\alpha c_*}{2^n L^2}\int_0^L\!\!\int_0^L
                (G^r*G^s)(2L+u+v)\dd u\dd v
              +O\big(\alpha/\Omega+\Omega^{-2}\big).
\]
Indeed $G^r*G^s\ge h/2$ on $[h/4,h/2]$. Hence $b\ge c_0\alpha$ and $\Omega\sqrt b\ge4/L$ for $\alpha\Omega^2$ sufficiently large. Every model with the prescribed $n$ intervals has the same correlation at each $t$. Proposition~\ref{prop:clock} proves the lower bound in \eqref{eq:fast}.

\subsection{A cheaper implementation for small amplitude}

It is enough to run the fast auxiliary mechanism on a fraction of the pieces. To preserve the observed law exactly, correlate the choices inside a pair. Take $p\in(0,1]$ with $p(1+p)/2=2\alpha$ and let $\rho_1=p,\rho_0=1-p$, omitting any zero mass. At baseline choose independent flags with this law on the pieces. A flag 1 uses the preceding mechanism. A flag 0 uses a trivial auxiliary state. At a center with flags $i,j$ use the density
\[
         \frac{P^{\mathrm{flag}}_{ij}}{\rho_j}
              \left(1+\tfrac12\mathbf1_{\{i=j=1\}} L(x,x')\right),
                 \qquad P^{\mathrm{flag}}_{ij}=(\mathbf1_{\{i=j\}}+\rho_j)/2 .
\]
Here $L(x,x')$ is the symmetric product in \eqref{eq:pair}, taken as zero for an inactive piece. The flag law $\rho_iP^{\mathrm{flag}}_{ij}$ is symmetric with marginals $\rho$. By centering, each piece retains its conditional law. The density is at least $1/4$, so the mixing proof still applies with a common constant. Given the base segments, integrating out the flags and auxiliary paths gives the original pair weight averaged over the original auxiliary paths, since $\rho_1 P^{\mathrm{flag}}_{11}/2=\alpha$. This proves equality of the entire observed laws.

The Markov factorization \eqref{eq:full} still holds with the new center weights. In the reversal ratio the denominator weights have bounded negative log. The positive log of the flag factor in the numerator is at most $-\log\rho_j$, with mean at most $\log 2$ per center by the flag marginal. All other center and boundary contributions are bounded. Only active pieces pay for auxiliary evolution, and $p\le4\alpha$. The expected total cost is at most $C(1+\alpha\Omega^2)$, which gives the upper bound in \eqref{eq:fast}.

\subsection{One law at infinitely many frequencies}

Choose the frequency independently for each piece, with probabilities $p_l=2^{-l}$ at $\Omega_l=s16^l$, $l\ge1$. The mark \eqref{eq:jumpmark} is centered even at a fixed frequency. The label is finite almost surely on each of the finitely many pieces of a bounded window. The likelihood factorization and mixing proof continue to hold without integrating the squared drift.

For a test at $\Omega_l$, replace $B_j$ in \eqref{eq:fastsignal} by
\[
     \sum_{m\ge1}p_m\left(
        \int_{z-h}^{z+h}\e^{-\I\Omega_l v/j} f_{\Omega_m/j}(v)\dd v
                      \right)^j
          =p_l(\I G(z)/2)^j+O(1/\Omega_l).
\]
For $m\ne l$, integration by parts gives a uniform bound $C/|\Omega_l-\Omega_m|$ on each integral. The frequency spacing gives the stated error. Thus the observed modulus is at least $c\alpha p_l^2$ for all large $l$. The lower bound on every competing cost grows at least as a constant times $\alpha\Omega_l^2p_l^2$, which tends to infinity. The examples also admit finite-cost approximants with the same mixing bound. Set the mark and drift to zero above label $L$. Conditional on the base paths and cuts, averaging out the auxiliaries changes an interior pair factor by at most $2\alpha\sum_{l>L}p_l$. The averaged factors are still normalized on each pair given the cut data. Applying $(x-y)\log(x/y)\le2(x-y)^2$ for $x,y\ge1/2$ at $T/2$ centers in expectation bounds the sum of the two observed divergences by $4\alpha^2T(\sum_{l>L}p_l)^2$.

\subsection{A pointwise discrepancy}

Take the product of a bounded reading equal to $1$ at $g(a)$ and $-1$ at $g(b)$ at the same interval centers with $t=0$. Again match boxes in order. Only $|c|\le h/2$ can contribute. On the left the $p$th reading then equals $(-1)^{p-1}\operatorname{sgn}(x_p-pD-c)$ almost surely, and on the right replace $c$ by $-c$. Integrating $f_\nu(v)$ against $\operatorname{sgn}(v-z)$ yields $-2\psi(z)\cos(\nu z)/\nu$. Consequently for frequencies $\Omega',\Omega''$ on the two sides the correction is
\[
 (-1)^{\binom{r+1}2+\binom{s+1}2}\alpha c_*2^n
 (r/\Omega')^r(s/\Omega'')^s
        \int_{\RR}\psi(c)^n\cos^r(\Omega' c/r)
                                \cos^s(\Omega'' c/s)\dd c .
\]
The integral is nonnegative because $\psi^n$ has nonnegative Fourier transform by convolution and the cosine powers have nonnegative exponential coefficients. For equal frequencies it is at least $2^{1-n}\int\psi^n$, by the two opposite extreme harmonics. The correction is therefore nonzero both for one frequency and for the countable mixture, completing Theorem~\ref{th:fast}.\hfill\qedsymbol
\appendix
\section{Path likelihood and reversal of the realization}\label{app:implementation}

We prove Proposition~\ref{prop:upper}. Denote the full auxiliary state by $U$ and its fresh law by $\rho$. Let $K_t$ be the joint forward kernel of $(X,U)$. Condition the future base path on $X_0$ once, then use independent auxiliary randomness and bounded-rate thinning. Path evaluation gives a jointly measurable version in time and state. At an independent mean-one exponential time the law from a fresh start is
\[
     \mu=\int_0^\infty\e^{-t}(\pi\otimes\rho)K_t\dd t
               =\pi(\dd y)p(y,u)\rho(\dd u).
\]
The density $p$ is bounded above and bounded away from zero. The label law and the uniform marginal of its angles are preserved, independently of the given base path. The remaining conditional probabilities have the bounds of Section~\ref{sec:memory}. The elapsed time since the previous cut in a minus piece, or the remaining time to the next cut in a plus piece, is exponential at a fixed time conditional on its sign. Thus $\mu$ is the baseline one-time law of $(X,U)$ under either sign. The paired changes preserve the marginal of each piece, so this is still true in the changed law.

\subsection{The two boundary terms}

Use a stationary Markov reference with the same independent $X$, sign process and autonomous main phase as in the baseline. At every sign change refresh $U$ from $\rho$. Within each piece freeze the label, run the auxiliary circles without drift and use a symmetric register with unit off-diagonal rates. This reference auxiliary evolution is reversible under $\rho$. For a piece or part of a piece $I$ seen within $[0,T]$, let $L_I^\to$ denote the likelihood of its forward procedure relative to this reference, both from a fresh law, given the base path. Write $L_I^\gets$ for the same likelihood computed on the reversed paths. Given the label the forward log likelihood is
\begin{align}
 \log L_I^\to
 &=\tfrac12\xi\cdot\Delta_I\widetilde\phi
                  -\tfrac14|\xi|^2|I|+\sum_{i\to j\ \mathrm{in}\ I}\log q_{ij}(t)
                  \notag\\
 &\qquad-\int_I\left(\sum_{j\ne i_t}q_{i_tj}(t)-(N-1)\right)\dd t ,
 \label{eq:locallikelihood}
\end{align}
where $\Delta_I\widetilde\phi$ is the increment of the continuous lift of the auxiliary angles and $i_t$ is the register. This follows from the Gaussian shift likelihood and then the finite jump densities conditional on the driving paths. All rates are bounded on each realized compact segment and register jumps avoid the countable set of base discontinuities almost surely. The drift comparison is conditional on the label, so no exponential moment of $\xi$ is needed.

With $m_t$ the sign, the density of the full changed window relative to this reference is
\begin{equation}\label{eq:full}
   p(X_0,U_0)^{\mathbf 1_{\{m_0=-\}}}
   p(X_T,U_T)^{\mathbf 1_{\{m_T=+\}}}
   \prod_{I:-}L_I^\to
   \prod_{I:+}L_I^\gets
   \prod_{c\ \mathrm{center\ in}\ [0,T]} w_c .
\end{equation}
To verify this, condition first on $\mathcal C$ and the phase under the baseline. At each exterior center with a visible partner, integrate out the wholly unseen piece, including its label. Both its marks are centered, so the weight averages to one even with all visible hidden states retained. Interior weights are measurable from the visible full path.

For the remaining baseline density condition only on the base path and sign process \emph{inside} $[0,T]$. The exterior gaps are then independent exponentials. The two base tails are independent given their respective endpoint values and the visible base path. Averaging the entrance for a minus piece truncated at the left gives $p(X_0,u)\rho(\dd u)$, and for a plus piece truncated at the right its reflection $p(X_T,u)\rho(\dd u)$. With no cuts exactly one entrance applies. Other entrances are fresh.

Split the window at any deterministic interior time. Almost surely there is no cut at that time. The oriented likelihood in the crossing piece factors across the split by additivity of \eqref{eq:locallikelihood}, including in reverse orientation. All other factors belong to one of the two closed halves. Under the Markov reference the halves are independent given the full state at the split. Weighting by a product of a past and a future function preserves this conditional independence, by separate normalization. Taking larger windows proves the Markov property. Time homogeneity follows by stationarity.

\subsection{Reversal with the state fixed}

For positive $\gamma$ compare the full paths on $[0,1]$ in the two directions. By the symmetry of the construction the reversed law is obtained by exchanging signs and negating the main phase. The reference changes only by reversing the phase drift. Thus its expected log ratio under the constructed law is $\omega^2/\gamma$, by the drift change from $\omega$ to $-\omega$ with variance rate $2\gamma$. The main phase retains its autonomous path law. The boundary terms in \eqref{eq:full} have bounded log ratios. Each tilt contributes a bounded log per cut, and the mean number of cuts is one.

In the ratio between the two orientations of \eqref{eq:locallikelihood} the holding terms cancel. In the direction of the procedure the remaining log ratio for each piece is
\[
          \xi\cdot\Delta_I\widetilde\phi+
                     \sum_{i\to j\ \mathrm{in}\ I}\log(q_{ij}/q_{ji}) .
\]
The expected absolute value can be bounded under the baseline because each single piece has exactly its original law given $\mathcal C$ and the phase. Conditional on the schedule, the first term has absolute first moment bounded by
$|I|\E|\xi|^2+\sqrt{2|I|\E|\xi|^2}$. For the second term each log ratio is bounded and the expected number of register jumps under the baseline is bounded by a constant times $|I|$. The expected number of pieces is finite. Thus the total expected log ratio is at most $\omega^2/\gamma+C_*$. Projection to partitions of $[0,1]$ and \eqref{eq:intrinsic} prove the claimed bound.\hfill\qedsymbol
\section{From functions of time gaps to a Markov register}\label{app:gates}

We prove Lemma~\ref{lem:filter}. Write $m=m_0$. The inner products in \eqref{eq:res} involve both endpoints, while entries in the register can use only the current state. The support conditions in \eqref{eq:kernelproduct} concern elapsed times, while every realized register has strictly positive transition rates.

\subsection{Separating two endpoint variables}

We use the classical Gaussian sign argument for Grothendieck's inequality \cite{groth}. In a separable real Hilbert space, let $u,v$ range over the unit ball. Then for a random label $Z$ there are jointly measurable functions $a_Z(u),b_Z(v)$ in $[-1,1]$ such that
\begin{equation}\label{eq:sign}
     \langle u,v\rangle=\sinh(\pi/2)\,\E[a_Z(u)b_Z(v)] .
\end{equation}
For completeness pad the vectors to length one in two distinct orthogonal extra directions. Take the signs of their projections on a common sequence of independent standard Gaussian coordinates, meaning the limits of the partial scalar sums. Use a fixed default if a sum fails to converge. These are Borel functions of the vector and the sequence and convergence holds almost surely for each fixed vector. By the uniform angle of a two-dimensional normal, the mean sign product is $h=(2/\pi)\arcsin\langle u,v\rangle$. Draw an odd positive integer $J$ with probability $(\pi/2)^J/(J!\sinh(\pi/2))$. Multiply $J$ independent copies of each sign and insert $(-1)^{(J-1)/2}$ on one side. The expected product equals $\sin(\pi h/2)/\sinh(\pi/2)$ as claimed.

\subsection{Separating the time gaps}

We claim there is one random label $\zeta$, including a real vector $\xi=(\xi_1,\ldots,\xi_m)$ of finite second moment, such that
\begin{equation}\label{eq:fourierrep}
    \e^{3S}G=C_0\Re\,\E_\zeta\!\left[
              A(\zeta)\exp\left(\I\sum_i\xi_i\Delta_i\right)
                             \prod_{i=1}^m F_i(X_{t_i},\zeta)\right].
\end{equation}
Here $C_0>0$, the complex coefficient $A$ has modulus at most one and the real functions $F_i$ have absolute value at most one. The expectation is over the label alone for fixed input values and gaps.

To prove the claim expand the product of differences in \eqref{eq:res}. In a triple, for the first endpoint use the Hilbert-valued function
\[
              a\ \longmapsto\ \psi_i(a)\e^{3a}K_a(x)
\]
extended by zero. Use the corresponding function for the second endpoint, with multiplication by $f$ in the term containing $m(x,z)$. Each is of class $C^4$ with compact support and derivatives through order four uniformly bounded in the endpoint. Under \eqref{eq:local}, on the support $a-\tau$ is bounded below by a positive number, and the spectral theorem bounds the $l$th derivative of the semigroup by $\sup_{\lambda\ge0}\lambda^l\e^{-(a-\tau)\lambda}$. The other gaps require just the scalar functions $\psi_i(a)\e^{3a}$.

Fourier inversion now applies to each gap separately. Four integrations by parts give decay $O((1+|\xi|)^{-4})$ uniformly in Hilbert norm. These claims also follow by testing against unit vectors and using the derivative bounds. Sample each frequency with density proportional to $(1+|\xi_i|)^{-4}$. The transforms divided by these sampling densities, including the inversion constants, remain uniformly bounded. This sampling law has finite second moment.

Take the bilinear extension of the real inner product when multiplying the two Fourier integrals at the endpoints. Expand real and imaginary parts and apply \eqref{eq:sign} to each resulting real inner product after division by fixed norm bounds. Middle-time factors are $1$ or $f$ (times $\one_C$ in the restricted case), and the initial spacer has state factor $1$. Use independent labels for the different triples. The finitely many choices of terms can be sampled with positive probabilities, absorbing the normalizations into $C_0$ and the bounded coefficient. This gives \eqref{eq:fourierrep}. All labels belong to standard Borel spaces, and all operations are measurable by separability.

\subsection{Implementing the product}

Use $m$ auxiliary circles with drifts $\xi_i$, their initial angles independently uniform. Write $\phi_0=0$ identically and form local factors
\[
    B_i=F_i(X,\zeta)\exp(\I(\phi_{i-1}-\phi_i)),\quad 1\le i\le m,
                       \qquad B_{m+1}=A(\zeta)\e^{\I\phi_m}.
\]
When $B_i$ is evaluated at $t_i$, including $t_{m+1}=\ell$, each angle enters as one increment over its own gap. Averaging their product over the angle paths therefore gives the product in brackets in \eqref{eq:fourierrep} times $\e^{-S}$.

To use only real entries, include $m+1$ independent fair bits in the label. At each factor choose its real or imaginary part according to the corresponding bit. Multiply the last chosen number by $\Re(\I^l)$, with $l$ the total number of imaginary choices. Write $\beta_i$ for these real numbers. Averaging their product over the bits gives $2^{-m-1}\Re\prod B_i$. The last bit and the total $l$ are available from the initial label.

Use the single chain in \eqref{eq:iterated}, $N=m+1$, with entries $\beta_1,\ldots,\beta_m$. Take as terminal mark $\beta_{m+1}$ times $e_m$ of the terminal register state divided by $\|e_m\|_\infty$. Combining the ordered integral, the circle averages and \eqref{eq:fourierrep} leaves
\[
                    \e^{-S}\e^{-S}\e^{3S}=\e^S .
\]
This proves \eqref{eq:desire} with $b_j=\delta^m/(2^{m+1}C_0\|e_m\|_\infty)$ before choosing register types. If $r\ne s$, choose a fresh fair type $j\in\{r,s\}$ in each label. Run its register and set the other mark to zero, halving each $b_j$. For $r=s$ use one register. Bounded entries permit a common positive $\delta$. The cancellations are exact after averaging the fresh labels and angles. They need not hold for each individual realization of the labels. \hfill\qedsymbol
\medskip
\noindent\textbf{Provenance.} OpenAI Codex developed the arguments, prepared the text and ran the checks. The accompanying Lean files verify finite prediction and entropy estimates in Section~\ref{sec:closure}, the finite edge inequality and the scalar steps in \eqref{eq:gridtest}. The probabilistic constructions and limits are proved in the text.
\begingroup
\small
\raggedright

\endgroup
\end{document}